\documentclass[10pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[textwidth=6in,textheight=8.5in,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage{float}
\usepackage[section]{placeins}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage{enumitem}
\setlist{itemsep=2pt,topsep=4pt,parsep=0pt}
\usepackage{titlesec}
\titleformat{\section}{\large\bfseries}{\thesection.}{0.5em}{}
\titleformat{\subsection}{\normalsize\bfseries}{\thesubsection.}{0.5em}{}
\titleformat{\paragraph}[runin]{\normalsize\bfseries}{}{0em}{}
\titlespacing*{\section}{0pt}{14pt plus 4pt minus 2pt}{7pt plus 2pt}
\titlespacing*{\subsection}{0pt}{11pt plus 3pt minus 2pt}{5pt plus 2pt}
\titlespacing*{\paragraph}{0pt}{7pt plus 2pt minus 1pt}{0.6em}
\usepackage[round,authoryear]{natbib}
\usepackage[hidelinks,pdftitle={Entropy Does Not Determine Minimax Regret},pdfauthor={Aria Figueredo}]{hyperref}
\usepackage{url}

\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newenvironment{bareproof}{\pushQED{\qed}\par}{\popQED\par\addvspace{6pt plus 2pt}}
\newcommand{\runin}[1]{\par\addvspace{6pt plus 2pt}\noindent\textbf{#1}\hspace{0.5em}\ignorespaces}
\begin{document}

\begin{center}
{\LARGE\bfseries Entropy Does Not Determine Minimax Regret\par}
\vspace{6pt}
{\large Faster rates for agnostic regression in non-Donsker classes,\\ and a convex class that resists them\par}
\vspace{14pt}
{\large Aria Figueredo\par}
\end{center}

\begin{abstract}
In distribution-free squared-loss regression over a class with metric entropy $\varepsilon^{-p}$, $p>2$, Rakhlin, Sridharan and Tsybakov proved the upper bound $n^{-1/p}$ on minimax regret and left open whether this is tight for unrestricted estimators. We show that the answer depends on the class. On the hyperrectangle they built to exhibit slow rates, and on $\ell_p$ balls over categorical inputs, the minimax regret is exactly of order $n^{-\beta(p)}$, where $\beta(p)=\min\{2/(p+2),\, 2/(2p-1)\}$. The same rate holds up to logarithms for Hölder classes of smoothness at most 1. Dewasurendra found this exponent earlier for multiclass omniprediction; we obtained our results independently. On these classes misspecification changes the exponent only for $p>3$, and the gain $\beta(p)-1/p$ is at most $1/15$. On the hyperrectangle and the $\ell_p$ ball, leaving the convex class improves the exponent and the batch rate is polynomially faster than the online rate. In the other direction, we construct a convex, centrally symmetric class of the same entropy on which no estimator beats $n^{-1/p}$, so entropy alone does not fix the rate. The lower bound $n^{-\beta(p)}$ extends, up to logarithms, to every convex class symmetric about zero with such entropy. Moving a rescaled copy of the hyperrectangle to the edge of the label range gives the faster rate $n^{-2/(p+1)}$ for every $p>2$, because noise is smaller near the edge. For $p>3$ this example refutes the literal form of an earlier claim of generality, which needs some condition such as a margin. On categorical inputs, shrinking the sample mean at each input by a factor proportional to the square root of its count attains the upper bound without logarithmic loss. A more elaborate estimator covers every class coded by coefficients in a weak $\ell_p$ ball on a fixed tree of partitions, but its bound matters only at enormous sample sizes.
\end{abstract}


\section{Introduction}\label{sec:intro}

Is $n^{-1/p}$ the best possible rate of minimax regret in agnostic regression over a class of entropy $\varepsilon^{-p}$ with $p>2$? \citet{rakhlin2013}, RST below, proved this upper bound and left open whether it is tight for unrestricted estimators. On the class RST built to exhibit slow rates, the rate is faster, and we determine its order exactly. On a convex class of the same entropy that we construct, no estimator does better. Entropy alone does not determine minimax regret.

Take the Lipschitz functions on the three-dimensional cube and ask how well a learner with $n$ samples can compete with the best of them. If the regression function is itself Lipschitz, the answer is the classical $n^{-2/5}$. If it is arbitrary, RST gave the upper bound $n^{-1/3}$. Describing functions on $\mathbb R^d$ with a bounded derivative of order $k<d/2$, they wrote that ``the rate of the minimax regret deteriorates to $n^{-k/d}$'', and added that ``here we compare only the upper bounds.''

For Lipschitz functions in three dimensions the true rate is still $n^{-2/5}$, up to logarithms. In four dimensions, again up to logarithms, it is $n^{-2/7}$, between the well-specified $n^{-1/3}$ and the $n^{-1/4}$ of that upper bound.

The general question concerns classes $\mathcal F$ whose $L_2$ metric entropy is of order $\varepsilon^{-p}$. For $p>2$ these are the non-Donsker, or massive, classes. RST proved that the minimax regret $V_n(\mathcal F)$, the worst-case excess risk of the best estimator over all distributions, is at most of order $n^{-1/p}$, while the minimax risk $W_n(\mathcal F)$ in the well-specified model is at most of order $n^{-2/(p+2)}$. On the hyperrectangle $\mathcal B_p=\{f:\mathbb N\to[-1,1]:\lvert f(j)\rvert\le j^{-1/p}\}$, where $\mathbb N=\{1,2,\dots\}$, they proved that $W_n$ is of that order and that $V_n\gtrsim n^{-1/(p-1)}$, which separates the two rates for $p>4$. They then remarked that ``for $p>2$, the $n^{-1/p}$ lower bound can be shown for any estimator taking values within the class $\mathcal F$. Obtaining such a lower bound for any estimator remains an open problem.''

Later work treated the upper bound as the answer. \citet{liang2015} recovered it through offset Rademacher complexity, which in their words ``does capture the correct rates for regression with larger classes''. \citet{rakhlin2015} wrote that ``the behavior of empirical entropy characterizes the optimal rates for i.i.d. learning with square loss'', and \citet{vijaykumar2021} described matching these bounds as matching ``the optimal rates for the square loss''.

The open problem has two readings, and they have opposite answers.

\runin{On RST's own class, no.} Let $\beta(p)=\min\{2/(p+2),\,2/(2p-1)\}$, which exceeds $1/p$ for every $p>2$. We prove $V_n(\mathcal B_p)\asymp n^{-\beta(p)}$ (Theorem~\ref{r7}). The same holds for the unit $\ell_p$ ball on categorical inputs and, up to logarithmic factors, for Hölder balls of smoothness $s\le1$ on $[0,1]^D$ with $p=D/s$, in each case under arbitrary design. For $p>3$ the lower bound hides rare, noiseless signals among points of pure noise, each visited more often. The upper bound fits frequently visited inputs fully and shrinks the fit elsewhere by factors fixed in advance. On categorical inputs one formula does both: scale the mean of the $N$ labels seen at an input by $\min\{1,\gamma\sqrt N\}$, with $\gamma$ of order $n^{-\beta(p)/2}$. For Hölder classes we use a version that splits the sample and groups inputs by estimated mass. It applies to any class coded by coefficients in a weak $\ell_p$ ball on a fixed tree of nested sets.

\runin{In general, yes.} For every $p>2$ there is a convex, centrally symmetric class with entropy of order $\varepsilon^{-p}$ on which $V_n$ is of order $n^{-1/p}$ (Theorem~\ref{r12}). At the scale that matters for $n$ samples, the class is generated by a codebook of about $2^{2n}$ unrelated sign patterns, too many for the sample to single one out. This is model-selection aggregation carried past the point where selection is possible, and then convexified. Together with the rate on $\mathcal B_p$, this separates two convex, centrally symmetric classes with the same entropy.

\runin{The same exponent in omniprediction.} The exponent $\beta(p)$ appeared earlier in another problem. In a preprint posted in December 2026, \citet{dewasurendra2026omni} studies multiclass omniprediction, where one forecast over $K$ outcomes must compete with the best of a fixed finite set of forecasts under every strongly proper Lipschitz loss at once. The class of these losses has entropy of order $\varepsilon^{-(K-1)}$. With $p=K-1$, the number of samples needed for regret $\varepsilon$ is $\varepsilon^{-1/\beta(p)}$ up to logarithms, and the lower bound for $p>3$ also hides rare informative points among fewer uninformative points of larger mass. That preprint has priority for the exponent and for this mechanism. We obtained our results independently. Neither set of theorems implies the other as stated: there the rich class is the family of losses and the comparators are few, while here the rich class is that of the comparators and the loss is fixed. Section~\ref{sec:related} compares the two in more detail.

\runin{How far the lower bound reaches.} The rate $n^{-\beta(p)}$ is the fast end of the range for a broad family. Every convex class $\mathcal F=-\mathcal F$ with entropy $\Omega(\varepsilon^{-p})$ has $V_n\gtrsim n^{-\beta(p)}$ up to logarithms, and so does every convex class that stays a fixed distance inside the range of the labels. The cubes behind this reduction are due to \citet{mendelson2003}. Some such condition is necessary. If $\frac12\mathcal B_p$ is moved against the upper end of the range, its covering numbers stay the same under every design, yet both $W_n$ and $V_n$ drop to order $n^{-2/(p+1)}$, which is faster than $n^{-\beta(p)}$ for every $p>2$ (Proposition~\ref{r5}). The cause differs from the one behind the separation above. Labels whose mean lies near the edge of the range have small variance, and a simple estimator with values in the class exploits this. \citet{zheng2026} found this rate for such boxes in the well-specified model. The same proposition shows that no class with two-sided entropy of order $\varepsilon^{-p}$ has $W_n$ below order $n^{-2/(p+1)}$, wherever it lies in the range. RST remarked after their lower bound (24), without proof, that the bound $n^{-1/(p-1)}$ holds up to logarithms for any class with this entropy. We read that remark as assuming room for the labels on both sides of the class, an assumption two of the authors made in related work. With a margin as wide as the range of the class, the remark holds for every class. Our example shows that for $p>3$ the assumption cannot be dropped. At $p=3$ Proposition~\ref{r5}(b) proves the remark for classes with two-sided entropy, and for $2<p<3$ the question stays open.

\begin{table}[htbp]
\centering\small
\caption{Summary of results. Here $\tilde O$ and $\tilde\Theta$ hide polylogarithmic factors. For convex symmetric classes the lower bound is free of logarithms when the entropy is bounded on both sides and loses one logarithm when it is bounded only from below.}\label{tab:results}
\begin{tabular}{lll}
\toprule
Class, with $p>2$ & Minimax regret $V_n$ & Result \\
\midrule
Hyperrectangle $\mathcal B_p$; $\ell_p$ ball on $\mathbb N$ & $\Theta(n^{-\beta(p)})$ & Theorem~\ref{r7} \\
Closed absolute convex hull of scaled codebooks & $\Theta(n^{-1/p})$ & Theorem~\ref{r12} \\
Coefficients in a weak $\ell_p$ ball on categorical inputs & $O(n^{-\beta(p)})$ & Theorem~\ref{r6} \\
\begin{tabular}[t]{@{}l@{}}Convex orthosymmetric class on a countable\\domain, with two-sided entropy\end{tabular} & $\Theta(n^{-\beta(p)})$ & Corollary~\ref{r8} \\
Hölder ball on $[0,1]^D$, $s\le1$, $p=D/s$ & $\tilde\Theta(n^{-\beta(p)})$ & Corollary~\ref{r11} \\
Coefficients in a weak $\ell_p$ ball on a fixed tree & $\tilde O(n^{-\beta(p)})$ & Theorem~\ref{r10} \\
Any class embedding cubes as in Definition~\ref{r1} & $\Omega(n^{-\beta(p)})$ & Theorem~\ref{r2} \\
Any convex class $\mathcal F=-\mathcal F$ & $\Omega(n^{-\beta(p)})$ & Corollary~\ref{r3} \\
$\mathcal B_p$ or $\ell_p$ ball, proper estimators & $\Omega(n^{-1/p})$ & Corollary~\ref{r13} \\
Copy of $\mathcal B_p$ at the edge of the label range & $\Theta(n^{-2/(p+1)})$ & Proposition~\ref{r5} \\
Any class with two-sided entropy, no margin needed & $\Omega(n^{-2/(p+1)})$ & Proposition~\ref{r5} \\
Schatten ball of operators, index $p$ & $\tilde\Theta(n^{-\beta(p)})$ & Theorem~\ref{r25} \\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:results} summarizes the results, and Table~\ref{tab:exp} compares exponents $e$ in $n^{-e}$.

\begin{table}[htbp]
\centering\small
\caption{Exponents $e$ in rates $n^{-e}$. The previous lower bound is the larger of RST's lower bounds (23) and (24).}\label{tab:exp}
\begin{tabular}{rrrrr}
\toprule
$p$ & \begin{tabular}[b]{@{}r@{}}Well specified,\\$2/(p+2)$\end{tabular} & \begin{tabular}[b]{@{}r@{}}Previous lower bound\\for regression\end{tabular} & $\beta(p)$ & $1/p$ \\
\midrule
2.5 & 0.444 & 0.444 & 0.444 & 0.400 \\
3 & 0.400 & 0.400 & 0.400 & 0.333 \\
4 & 0.333 & 0.333 & 0.286 & 0.250 \\
6 & 0.250 & 0.200 & 0.182 & 0.167 \\
\bottomrule
\end{tabular}
\end{table}

The gain in exponent, $\beta(p)-1/p$, is modest. It is largest at $p=3$, where it equals $1/15$, and it is $1/28$ at $p=4$ and about $0.015$ at $p=6$. Even with equal constants and no logarithms, $n^{-\beta(p)}$ is smaller than $n^{-1/p}$ by a factor of two only from about $n=3.3\cdot10^4$ at $p=3$ and $n=2.7\cdot10^8$ at $p=4$.

Whether the faster rate is visible at ordinary sample sizes depends on the estimator. On categorical inputs it can be. For the $\ell_p$ ball and four values of $p$ between $2.5$ and $6$, we computed an upper bound on the worst-case regret of the square-root rule that lies between $0.85$ and $1.25$ times $n^{-\beta(p)}$ for $n$ from $10^2$ to $10^5$. At $p\in\{2.5,3,4\}$ this bound is below a lower bound valid for every proper estimator from $n=10^3$ on. That early onset relies on a constant in the rule that we tuned on the same computation, and part of the advantage comes from constants as well as from the exponent. With this constant set to $1$ the onset moves later at $p=2.5$ and $p=4$, beyond $n=10^5$ at $p=2.5$ (Appendix~\ref{sec:s53}). On trees the situation is different. Our estimator there outputs zero until $n$ is about $10^{10}$ at $p=3$, and the bound obtained by adding up the terms of its proof falls below $n^{-1/p}$ near $n=10^{54}$ for $B=1$ and a tree with two levels. The upper bounds for Hölder classes and trees therefore concern the asymptotic theory. The lower bounds of Theorems~\ref{r2} and~\ref{r12} hold from $n=1$ and $n=8$.

Two classes with the same entropy can thus have polynomially different minimax regret. Our reading of the difference is a heuristic drawn from these examples. In the fast classes the comparator's advantage splits into separate contributions along a coordinate system fixed in advance, and the number of coordinates that matter at a given scale is comparable to the entropy at that scale. Each observation is then informative about its own coordinates. In the slow class an observation is useful only through the identity of one codeword among far too many. Convexity and central symmetry do not tell the two apart, and we do not claim that a fixed coordinate system is by itself enough for the fast rate.

Three consequences follow.

\begin{itemize}
\item
  \textbf{Where misspecification starts to matter depends on the class.} RST placed the split between $V_n$ and $W_n$ at $p=2$ on the strength of upper bounds and proved it for $p>4$. In the worst case over classes, Theorem~\ref{r12} confirms a split for all $p>2$, since RST's upper bound (15) gives $W_n=O(n^{-2/(p+2)})$ for that class. On $\mathcal B_p$ the exponents agree for $2<p\le3$ and differ for every $p>3$. On the copy of $\mathcal B_p$ at the edge of the range they agree for every $p>2$.
\item
  \textbf{Empirical risk minimization is suboptimal on RST's class.} RST (Section~6) concluded that in the misspecified case ``ERM enjoys optimality only for the other extreme -- massive nonparametric classes.'' That remains true for the class of Theorem~\ref{r12}. On $\mathcal B_p$ and the $\ell_p$ ball, every estimator with values in the class pays $\Omega(n^{-1/p})$, a bound we read off from the proof of Theorem 13 of \citet{liang2015}. On these two convex classes, leaving the class improves the exponent.
\item
  \textbf{Batch and online rates separate.} \citet{rakhlin2014} proved $n^{1-1/p}$ for online regret. Where sequential and empirical entropies match, they concluded, ``the rates for statistical learning with squared loss and online nonparametric regression are the same.'' Their longer version \citep{rakhlin2015} adds: ``A deeper understanding of this phenomenon is of a great interest.'' For $\mathcal B_p$, the $\ell_p$ ball and the Hölder classes, the per-round online rate is $n^{-1/p}$ and the batch rate is polynomially faster (Appendix~\ref{sec:restrapp}).
\end{itemize}

We have no criterion that decides the rate for a general class. Section~\ref{sec:limits} discusses this and the other limits of the results. Appendix~\ref{sec:schatten} extends the rate to Schatten balls of linear operators, where the coordinates come from the data. The core theorems behind the separation, including Theorem~\ref{r7} on $\mathcal B_p$ and Theorem~\ref{r12}, were checked in the Lean proof assistant.

\section{Setting}\label{sec:setting}

Let $\mathcal X$ be a measurable space and $\mathcal F$ a class of measurable functions $f:\mathcal X\to[-1,1]$. The data $(X_i,Y_i)_{i\le n}$ are i.i.d. from a distribution $P$ on $\mathcal X\times[-1,1]$ with marginal $\mu$ on $\mathcal X$ and regression function $\eta(x)=\mathbb E[Y\mid X=x]$. The risk of $f$ is $L(f)=\mathbb E(f(X)-Y)^2$. Following RST, the \emph{minimax regret} is
\[
V_n(\mathcal F)=\inf_{\hat f}\sup_P\Bigl(\mathbb E L(\hat f)-\inf_{f\in\mathcal F}L(f)\Bigr),
\]
where the infimum runs over all estimators with values in the measurable functions $\mathcal X\to[-1,1]$ and the supremum over all distributions. Estimators may be randomized. We call this the agnostic or misspecified setting: $\eta$ may lie anywhere outside $\mathcal F$, and performance is measured against the best member of $\mathcal F$, the \emph{comparator}. The \emph{minimax risk} $W_n(\mathcal F)$ restricts the supremum to distributions with $\eta\in\mathcal F$. Since the set of estimators does not depend on $\mathcal F$, $V_n$ is nondecreasing in $\mathcal F$. It is nonincreasing in $n$, and $W_n\le V_n$. RST work on $[0,1]$; the change of scale $y\mapsto(1+y)/2$ divides every risk by 4. We require $(S,x)\mapsto\hat f_S(x)$, the prediction of the estimator trained on a sample $S$, to be jointly measurable. The estimators of Theorems~\ref{r6} and \ref{r10} have this property because their domains or trees are countable. Their bounds hold uniformly over $f\in\mathcal F$, so those theorems need no measurability assumption on the class. For the bounds imported from RST we assume the usual measurability conditions, as they do.

The \emph{gain} of $f$ over the zero function is $G(f)=L(0)-L(f)=\mathbb E[2f\eta-f^2]$. This is the population quantity in the proof of Theorem 13 of \citet{liang2015}, and it has the form of their offset Rademacher process, which is elsewhere usually centered at a risk minimizer. Excess risk equals $\sup_{f\in\mathcal F}G(f)-G(\hat f)$.

Let $N(\mathcal F,\varepsilon,L_2(\mu))$ be the least number of closed balls of radius $\varepsilon$ in $L_2(\mu)$, with centers anywhere, that cover $\mathcal F$. The \emph{uniform entropy}, often called Koltchinskii--Pollard entropy, is $H(\mathcal F,\varepsilon)=\sup_\mu\log N(\mathcal F,\varepsilon,L_2(\mu))$, with the supremum over all probability measures on $\mathcal X$ and natural logarithms. RST's empirical entropy $H_2$ restricts the supremum to empirical measures on $n$ points, so $H_2(\mathcal F,\varepsilon)\le H(\mathcal F,\varepsilon)$. Their estimator uses an initial net with centers inside the class, which costs at most a factor of two in the radius.

For a real vector $\theta$ indexed by a countable set, $\theta_{k}^{\star}$ denotes the $k$-th largest entry of $\lvert\theta\rvert$, and $\lVert\theta\rVert_{p,\infty}=\sup_k k^{1/p}\theta_{k}^{\star}$ is the weak $\ell_p$ quasi-norm. Both the unit $\ell_p$ ball and the hyperrectangle $\mathcal B_p=\{f:\mathbb N\to[-1,1]:\lvert f(j)\rvert\le j^{-1/p}\}$ lie in $\{\lVert\theta\rVert_{p,\infty}\le1\}$. Throughout, $p>2$ and
\[
\beta(p)=\min\Bigl\{\frac2{p+2},\ \frac2{2p-1}\Bigr\}.
\]

The two branches meet at $p=3$. We write $C_p$ for a constant that depends only on $p$ and may change between occurrences, $c_p$ for a positive constant of the same kind in a lower bound, and $c$ for an absolute constant unless stated otherwise.

\section{Two answers to one question}\label{sec:main}

We state the two ends of the separation first. The hyperrectangle $\mathcal B_p$ and the class of Theorem~\ref{r12} are both convex and centrally symmetric, and both have uniform entropy of order $\varepsilon^{-p}$.

\subsection{On RST's class the rate is faster}\label{sec:fast}

\begin{theorem}[The hyperrectangle and norm balls on categorical inputs]\label{r7}

Let $\mathcal X=\mathbb N$. For $\mathcal F=\mathcal B_p$ and for $\mathcal F=\{f:\lVert f\rVert_{\ell_p}\le1\}$, and all $n\ge1$,
\[
c\,n^{-\beta(p)}\le V_n(\mathcal F)\le C_p\,n^{-\beta(p)}.
\]

\end{theorem}

The upper bound is attained by the estimator of Theorem~\ref{r6}, which shrinks the sample mean at each input by a factor proportional to the square root of its count and capped at 1. The lower bound follows from Theorem~\ref{r2}. Appendix~\ref{sec:s52} has the proof.

For $\mathcal B_p$, RST's (15) and (23) give $W_n\asymp n^{-2/(p+2)}$. So on that class $V_n$ and $W_n$ have the same order for $2<p\le3$ and different exponents for every $p>3$. The same comparison holds for the $\ell_p$ ball, and up to logarithms for the Hölder classes below, since both have entropy $O(\varepsilon^{-p})$, so that RST's (15) applies, and Proposition~\ref{r15} bounds $W_n$ from below. For Hölder classes the entropy bound is classical; for the $\ell_p$ ball it is proved in Appendix~\ref{sec:s52}.

\subsection{On another class the old rate is tight}\label{sec:slow}

\begin{theorem}[A convex class on which no estimator improves]\label{r12}

For every $p>2$ there is a class $\overline{\mathcal F}$ on a countable domain that is convex, centrally symmetric ($\overline{\mathcal F}=-\overline{\mathcal F}$) and closed under pointwise convergence, such that $H(\overline{\mathcal F},\varepsilon)\le C_p\varepsilon^{-p}$ for all $\varepsilon>0$, $H(\overline{\mathcal F},\varepsilon)\ge c_p\,\varepsilon^{-p}$ for all sufficiently small $\varepsilon>0$, and
\[
\tfrac14n^{-1/p}\le V_n(\overline{\mathcal F})\le C_pn^{-1/p}\qquad\text{for all }n\ge8.
\]

\end{theorem}

The same bounds hold for the nonconvex generating class $\mathcal F$, a union of scaled codebooks of sign patterns whose closed absolute convex hull is $\overline{\mathcal F}$. The lower bound uses a known uniform marginal and noiseless labels. The class is fixed independently of $n$. Appendix~\ref{sec:slowapp} constructs it.

\section{General lower and upper bounds}\label{sec:general}

\subsection{Lower bounds}\label{sec:lower}

\begin{definition}[Embedded cubes]\label{r1}

The class $\mathcal F$ \emph{embeds cubes with constant} $\kappa\in(0,1/2]$ if for every integer $M\ge1$ there are distinct points $z_0,\dots,z_M\in\mathcal X$, each a measurable singleton, such that for each $\sigma\in\{-1,0,1\}^M$ some $f\in\mathcal F$ satisfies $f(z_0)=0$ and $f(z_i)=\kappa M^{-1/p}\sigma_i$ for all $i\in[M]$.

\end{definition}

The closest relative is the fixed-scale dimension of \citet[Definition 11]{jia2025gap}, which counts points on which a class realizes every vertex of a cube exactly. It requires equal side lengths on all coordinates and is otherwise close to the zero-tolerance form of the gapped scale-sensitive dimension of \citet{anthony2000} that the same authors use for lower bounds on offset processes. Both exclude the overshoot that fat shattering permits. For convex classes the difference disappears, as \citet{mendelson2003} observed (Lemma~\ref{r16} below). Definition~\ref{r1} also asks for a common center at zero, the midpoint of each coordinate, and one extra point held at zero.

\begin{theorem}[Lower bound from embedded cubes]\label{r2}

If $\mathcal F$ embeds cubes with constant $\kappa$, then $V_n(\mathcal F)\ge c_\kappa\,n^{-\beta(p)}$ for all $n\ge1$, where $c_\kappa>0$ depends only on $\kappa$. For $p>3$ and $n\ge100$ one has the explicit bound $V_n(\mathcal F)\ge0.16\,\kappa\,(0.1\kappa)^{1/p}\,n^{-2/(2p-1)}$.

\end{theorem}

The branch $n^{-2/(p+2)}$ is the classical well-specified bound. The branch $n^{-2/(2p-1)}$ improves on RST's $n^{-1/(p-1)}$. The same exponent was proved earlier for multiclass omniprediction by \citet[Theorem 3]{dewasurendra2026omni}, with a lower bound of the same kind. Appendix~\ref{sec:lowerapp} has the proof.

Cubes of this kind follow from entropy alone when the class is convex and symmetric, with a logarithmic loss unless the entropy is two-sided. For the next two results assume that singletons of $\mathcal X$ are measurable and that $H(\mathcal F,\varepsilon)\ge c_0\varepsilon^{-p}$ for all $0<\varepsilon\le\varepsilon_0$. We say that the entropy is \emph{two-sided} if in addition $H(\mathcal F,\varepsilon)\le C_0\varepsilon^{-p}$ for all $\varepsilon>0$ and the lower bound already holds with the supremum restricted to finitely supported measures.

\begin{corollary}[Every convex symmetric class]\label{r3}

Let $\mathcal F$ be convex with $\mathcal F=-\mathcal F$ and satisfy the entropy lower bound above. Then $V_n(\mathcal F)\ge c\,(n\log n)^{-\beta(p)}$ for all $n\ge n_0$. If the entropy is two-sided, $V_n(\mathcal F)\ge c\,n^{-\beta(p)}$ for all $n\ge1$. Here $c>0$ and $n_0$ depend only on $p$, $c_0$, $\varepsilon_0$ and, in the second case, $C_0$.

\end{corollary}

The passage from entropy to cubes is the theorem of \citet{mendelson2003}, and the logarithm disappears in the two-sided case by the refinement of \citet{rudelson2004}. Combined with RST's upper bound (14), which assumes that empirical minimizers exist, the corollary places the exponent of $V_n(\mathcal F)$, when it exists, in $[1/p,\beta(p)]$ for every convex symmetric class with two-sided entropy. Theorems~\ref{r7} and~\ref{r12} attain the two ends.

\begin{corollary}[Convex classes with a margin]\label{r4}

The conclusions of Corollary~\ref{r3} hold for every convex $\mathcal F$ whose members take values in $[-1+\delta,1-\delta]$ for a fixed $\delta\in(0,1]$, with the constants depending also on $\delta$.

\end{corollary}

The same proof applies when functions range over $[-1,1]$ and labels over $[-1-\delta,1+\delta]$. Lower bounds for arbitrary classes have long relied on such room around the class. \citet[Lemma 9]{rakhlin2014} take responses in $[-4,4]$ for functions in $[-1,1]$. \citet[Section~2.4]{jia2025gap} point out that this makes ``the problem misspecified in an atypical manner'' and write that they ``are not aware of other general proof techniques that circumvent this.'' For batch regret the next example shows that some condition of this kind is unavoidable. For sequential probability assignment with log loss, \citet[Theorem 11]{jia2025sqrt} prove cumulative regret of order at least $n^{(p-1)/p}$ for any class with values in $[7/16,9/16]$ whose sequential square-root entropy grows like $\varepsilon^{-p}$.

\begin{proposition}[A class at the edge of the range]\label{r5}

(a) Let $\mathcal F^+$ consist of the functions $f(j)=1-\frac12(j^{-1/p}-g(j))$ with $g\in\mathcal B_p$, so that $1-j^{-1/p}\le f(j)\le1$ for each $j\in\mathbb N$. This class is convex and $H(\mathcal F^+,\varepsilon)=H(\mathcal B_p,2\varepsilon)$, which is of order $\varepsilon^{-p}$ for small $\varepsilon$. For all $n\ge1$,
\[
c_p\,n^{-2/(p+1)}\le W_n(\mathcal F^+)\le V_n(\mathcal F^+)\le C_p\,n^{-2/(p+1)}.
\]
The upper bound is attained by an estimator with values in $\mathcal F^+$.

(b) Let $c_0,C_0,\varepsilon_0>0$ and let $\mathcal F$ be any class of measurable functions $\mathcal X\to[-1,1]$ with $H(\mathcal F,\varepsilon)\ge c_0\varepsilon^{-p}$ for all $0<\varepsilon\le\varepsilon_0$ and $H(\mathcal F,\varepsilon)\le C_0\varepsilon^{-p}$ for all $\varepsilon>0$. Then $V_n(\mathcal F)\ge W_n(\mathcal F)\ge c\,n^{-2/(p+1)}$ for all $n\ge1$, where $c>0$ depends only on $p$, $c_0$, $C_0$ and $\varepsilon_0$. The lower bound on the entropy need not hold over finitely supported measures.

\end{proposition}

Part (b) assumes neither convexity nor a margin, and part (a) shows that its exponent cannot be improved in general. Since $2/(p+1)>\beta(p)$ for every $p>2$ and $2/(p+1)>1/(p-1)$ exactly when $p>3$, we have $V_n(\mathcal F^+)=o(n^{-\beta(p)})$ throughout and $o(n^{-1/(p-1)})$ for $p>3$.

The comparison is sharpest with $\frac12\mathcal B_p=\{\frac12g:g\in\mathcal B_p\}$. Adding the fixed function $j\mapsto1-\frac12j^{-1/p}$ maps this class onto $\mathcal F^+$, so the two have the same covering number $N(\cdot,\varepsilon,L_2(\mu))$ for every $\mu$ and every $\varepsilon$. Yet $\frac12\mathcal B_p$ embeds cubes with $\kappa=1/4$ and lies in the unit weak $\ell_p$ ball, so Theorems~\ref{r2} and \ref{r6} give $V_n(\frac12\mathcal B_p)\asymp n^{-\beta(p)}$ with constants depending only on $p$. At $p=3$ the exponents are $2/5$ and $1/2$. By Proposition~\ref{r15}, $W_n(\frac12\mathcal B_p)\gtrsim n^{-2/(p+2)}$.

This gap has a different source from the separation between Theorems~\ref{r7} and \ref{r12}. Both boxes have the same coordinates, and what changes is the noise. A label in $[-1,1]$ with mean $1-t$ has variance at most $2t$. Inside an interval of width $a$ next to the edge, estimating the mean at one input therefore costs about $a/N$ after $N$ visits, where near the center it costs about $1/N$. Misspecification adds nothing to the exponent, because a mean far below the interval is recognized quickly and the best prediction is then the lower endpoint. Leaving the class is unnecessary. \citet[Theorem 6.1 and Section~6.1]{zheng2026} obtained the rate $n^{-2/(p+1)}$ for this box in a study of distribution-dependent rates, where the proof contains matching uniform bounds for the well-specified model. Appendix~\ref{sec:edge} gives the proofs and discusses what they mean for RST's remark that (24) holds for any class.

\subsection{Upper bound on categorical inputs}\label{sec:cat}

\begin{theorem}[Shrinkage by the square root of the count]\label{r6}

Let $\mathcal X$ be countable and $B\ge1$, and suppose $\lVert f\rVert_{p,\infty}\le B$ for every $f\in\mathcal F$. For each $x\in\mathcal X$ let $N_x$ be the number of samples with $X_i=x$ and $S_x$ the sum of their labels. Fix $\gamma_0\in(0,1]$, put $\gamma=\gamma_0n^{-\beta(p)/2}$ and predict
\[
\hat f(x)=\min\{1,\gamma\sqrt{N_x}\}\,\frac{S_x}{N_x}\quad\text{if }N_x\ge1,\qquad\hat f(x)=0\text{ otherwise.}
\]

Then for every $n\ge1$ and every distribution $P$,
\[
\mathbb EL(\hat f)-\inf_{f\in\mathcal F}L(f)\le C\,B^2n^{-\beta(p)},
\]
where $C$ depends only on $p$ and $\gamma_0$.

\end{theorem}

The estimator uses the whole sample at once, has no fallback case and does not depend on $B$. Scaling each group mean by a factor that grows with the size of the group is the classical way to regularize categorical regressors. Ridge regression on group indicators uses $N/(N+\lambda)$, and \citet{heiler2019} place weights of this form inside a broader family of shrinkage estimators for group means. In James--Stein shrinkage with unequal variances, reviewed by \citet{morris2012}, the usual empirical Bayes weight is the ratio of the prior variance to the total variance, which has the same form when the noise variance is proportional to $1/N$. The square-root weight differs in that it shrinks less than ridge at small counts and reaches full weight at a finite count. Like ridge, it holds the cost of noise per unit mass below a fixed level, here $\gamma^2$, at every count. We have not found this weight, or an analysis of per-group shrinkage against a comparator, in earlier work.

\begin{corollary}[Orthosymmetric classes]\label{r8}

Let $\mathcal X$ be countable and let $\mathcal F$ be \emph{orthosymmetric}: changing the sign of any $f\in\mathcal F$ on any subset of $\mathcal X$ gives another member of $\mathcal F$. If $\log N(\mathcal F,\varepsilon,L_2(\mu))\le C_0\varepsilon^{-p}$ for every finitely supported $\mu$ and every $\varepsilon>0$, then $V_n(\mathcal F)\le C_{p,C_0}\,n^{-\beta(p)}$ for all $n\ge1$. If moreover $\mathcal F$ is convex and the supremum of this entropy over finitely supported $\mu$ is at least $c_0\varepsilon^{-p}$ for all small $\varepsilon>0$, then $V_n(\mathcal F)\asymp n^{-\beta(p)}$ for all $n\ge1$, with constants depending only on $p$, $c_0$, $C_0$ and the range of $\varepsilon$ in the lower bound.

\end{corollary}

Only invariance under sign changes is required for the upper bound. Orthosymmetric bodies are the setting in which \citet{donoho1990} reduced minimax risk to inscribed hyperrectangles. The upper bound assumes neither convexity nor a prescribed order of the coordinates. Ellipsoids, weighted $\ell_q$ balls and other unconditional bodies qualify whenever they meet the entropy hypothesis.

\subsection{Upper bound on trees}\label{sec:tree}

\begin{definition}[Classes coded on a partition tree]\label{r9}

A \emph{partition tree} with $d$ levels on $\mathcal X$, chosen without looking at the data, is a rooted tree whose nodes $v$ carry measurable sets $S_v$, with $S_{\mathrm{root}}=\mathcal X$, such that the sets of the children of each node are pairwise disjoint subsets of the parent's set. Each node has at most countably many children. The root has level $\mathrm{lev}(\mathrm{root})=0$, each child of $v$ has level $\mathrm{lev}(v)+1$, and every level lies in $\{0,\dots,d-1\}$. We say that $\mathcal F$ is \emph{coded} on the tree with parameters $(p,B,\tau)$ if for every $f\in\mathcal F$ and every probability measure $\mu$ there are coefficients $\theta=(\theta_v)$ with $\lVert\theta\rVert_{p,\infty}\le B$ and $\lVert f-\sum_v\theta_v\mathbf 1_{S_v}\rVert_{L_2(\mu)}\le\tau$.

\end{definition}

Children need not cover their parent. Each point lies in at most $d$ node sets, so the sum is finite. The coefficients may depend on $\mu$, but every example below uses one vector for all $\mu$. When one vector $\theta$ serves every $\mu$, imposing the condition at point masses makes it a condition in the supremum norm. The representation is that of a Haar multiresolution and of the chaining trees that \citet{liautaud2024} use for online Hölder regression. That the decay of sorted coefficients in an unconditional basis governs estimation goes back to \citet{donoho1993} and \citet{johnstone1994}.

\begin{theorem}[Upper bound for classes coded on a tree]\label{r10}

Let $B\ge1$. If $\mathcal F$ is coded with parameters $(p,B,1/n)$ on a partition tree with $d$ levels, then for all $n\ge2$
\[
V_n(\mathcal F)\le C_pB^2d^2(1+\log n)\,n^{-\beta(p)}.
\]

\end{theorem}

The estimator of Appendix~\ref{sec:s55} attains this bound. It uses the tree and the constants $p$, $B$ and $n$, and never computes $\theta$. The tree may depend on $n$.

\begin{corollary}[Hölder classes]\label{r11}

Let $0<s\le1$, let $D$ be a positive integer with $p=D/s>2$, and let $\mathcal F=\{f:[0,1]^D\to[-1,1]:\lvert f(x)-f(x')\rvert\le\lvert x-x'\rvert_\infty^s\}$. Then for all $n\ge2$
\[
c\,n^{-\beta(p)}\le V_n(\mathcal F)\le C_{p,s}(1+\log n)^3\,n^{-\beta(p)}.
\]

\end{corollary}

The supremum in $V_n$ runs over all distributions on $[0,1]^D\times[-1,1]$, with no condition on the design. RST's example speaks of a bounded derivative of order $k<d/2$; the corollary covers the Hölder classes in that regime with $s\le1$.

\subsection{Restricted and sequential learners}\label{sec:restr}

\begin{corollary}[Proper estimators]\label{r13}

This is a consequence of the proof of Theorem 13 of \citet{liang2015}. Restrict the infimum in $V_n$ to estimators with values in $\mathcal F$. For all $n\ge1$ the result is at least $0.4\,n^{-1/p}$ for the unit $\ell_p$ ball on $\mathbb N$ and at least $\frac12(2n)^{-1/p}$ for $\mathcal B_p$. More precisely, for the $\ell_p$ ball and $\varphi(g)=2g-g^2$ it is at least
\[
\max_{M\in\mathbb N,\ M\ge n}\Bigl[\varphi(M^{-1/p})-\frac nM\varphi(n^{-1/p})\Bigr],
\]
which is asymptotic to $(2-2/p)\,p^{-1/(p-1)}n^{-1/p}$, about $0.77\,n^{-1/3}$ at $p=3$.

\end{corollary}

\begin{proposition}[Online regret]\label{r14}

This is the standard lower bound of \citet[Lemma 9]{rakhlin2014}. If $\mathcal F$ embeds cubes with constant $\kappa$, there is a distribution over sequences of $n$ rounds on which every online learner has expected cumulative regret at least $\kappa\,n^{1-1/p}$.

\end{proposition}

Appendix~\ref{sec:restrapp} discusses both.

\section{The ideas behind the proofs}\label{sec:ideas}

All the mechanisms are easiest to see on categorical inputs, where a function is a vector.

\subsection{Hiding signals among decoys}\label{sec:x231}

Spread the mass over $M=n/k$ points, so that each is seen $k<1$ times in expectation, and give each a fixed hidden sign as its label. A comparator of amplitude $(k/n)^{1/p}$ gains about $(k/n)^{1/p}$. An unrestricted learner can copy every label it sees and so captures a fraction of order $k$ of the mass. Balancing $k\approx(k/n)^{1/p}$ gives $n^{-1/(p-1)}$, the exponent of RST's (24), which rests on a noisy version of the same tradeoff.

Now add a smaller collection of \emph{decoys}, each seen about once in expectation and labeled by fresh coin flips. A point observed once is then most likely a decoy, and the posterior mean there is of order $k$. The learner's gain falls to order $k^2$. Balancing again,
\[
k^2\approx(k/n)^{1/p}\quad\Longrightarrow\quad k\approx n^{-1/(2p-1)},\qquad k^2\approx n^{-2/(2p-1)}.
\]

The proof has to handle one nuisance. If the type of a point determines its mass, the total mass is random and every observation says something about every point. We remove this dependence by revealing, separately for each point, the types of all the others.

\subsection{Shrinking by a fixed factor}\label{sec:x245}

Let point $i$ have mass $w_i$ and write $c_i=w_i\eta(i)$ and $A=\sum_ic_i^2$. Within the weak $\ell_p$ ball a comparator gains at most of order $A^{1/p}$ when $\lVert c\rVert_1\le1$ (Lemma~\ref{r17}). The learner observes $h_i=m^{-1}\sum_{t\le m}Y_t\mathbf 1\{X_t=i\}$, an unbiased estimate of $c_i$. If every mass is at most $\ell$, predicting $t\,h$ gains at least $2tA-t^2\ell(A+1/m)$ in expectation. The best $t$ gains $A^2/(\ell(A+1/m))$. For rare points $\ell\approx1/m$, and for weak signal this gain is about $m^2A^2$. The comparator is furthest ahead where
\[
A^{1/p}\approx m^2A^2\quad\Longrightarrow\quad A^{1/p}\approx m^{-2/(2p-1)}.
\]

For $p>3$ this is the exponent of the lower bound, seen from the other side. Because the worst case occurs at a single scale of $A$, the learner need not estimate $A$. A shrinkage factor chosen in advance for that scale loses little anywhere else (Lemma~\ref{r18}). Such predictions can be improper. The learner concedes unseen points, and in the tail one observation moves its prediction by $m^{-1/(2p-1)}$ up to logarithms and constants. For $p>3$ this step is of the order of the frequency $k$ in the hard instance. In that range it is about the square root of the target rate $R=m^{-\beta(p)}$, while the comparator in the hard instance has amplitude near $R$.

Points of larger mass need separate treatment. In a band of points with mass near $\lambda$ there are at most $1/\lambda$ points, and, leaving aside the cost of noise, the comparator's lead there is at most of order $\lambda^{2/p}$. We therefore fit every point of mass above $\lambda_{\mathrm{top}}=1/(mR)$ by its sample mean. There are at most $mR$ such points and each costs about $1/m$. The condition $\lambda_{\mathrm{top}}^{2/p}\le R$ holds exactly when the exponent in $R$ is at most $2/(p+2)$, and it is where the branch $2/(p+2)$ enters the upper bound.

On a tree the same scheme runs on every level at once. The heavy nodes cut $\mathcal X$ into cells, the residual of the cell means is uncorrelated with every heavy node, and light nodes are grouped by level and mass. Cross terms between levels cost a factor equal to the depth.

\subsection{One formula for all counts}\label{sec:x259}

On categorical inputs the three regimes above fit into a single rule. Predict $\min\{1,\gamma\sqrt N\}$ times the sample mean at an input seen $N$ times, with $\gamma\approx\sqrt R$ and $R=n^{-\beta(p)}$.

\begin{itemize}
\item
  At an input seen once the prediction has size at most $\gamma$. For $p>3$ this is the step $n^{-1/(2p-1)}$ of the tail.
\item
  The noise that the rule adds costs at most $\gamma^2\approx R$ per unit mass, whatever the count.
\item
  Full weight begins at $N=1/\gamma^2\approx1/R$, that is, at mass $1/(nR)$, which is $\lambda_{\mathrm{top}}$.
\end{itemize}

Because the weight depends on the observed count and the analysis conditions on that count, no part of the sample is spent on estimating masses. The deficit is also bounded one input at a time, so there are no bands whose separate worst cases add up to a logarithm.

\subsection{A class against the wall}\label{sec:x269}

Suppose that at an input every member of the class lies in $[1-a,1]$, and write $1-t$ for the regression function there. The labels have variance at most $2t$. If $t\le a$ and $N>1/a$, the sample mean of $N$ labels estimates $t$ with squared error about $a/N$. If $t$ is much larger than $a$, a number of samples of order $1/a$ usually suffices to see that the right prediction is $1-a$. In both cases the excess risk at the input is at most of order $\min\{a^2,a/N\}$, so each input adds at most about $a/n$ to the risk. On $\mathcal F^+$, summing this cost over the roughly $n^{p/(p+1)}$ inputs with $a\ge n^{-1/(p+1)}$ and charging $a^2$ on the rest gives $n^{-2/(p+1)}$. Near the center of the range each input costs about $1/n$ in the well-specified model, and the same balance gives $n^{-2/(p+2)}$. The hard instances above also need the labels to fall on both sides of the class. Here the regression function can be far from the interval on one side only.

\subsection{Too many codewords}\label{sec:x273}

Suppose the class at scale $\varepsilon$ consists of $2^{2n}$ functions $\varepsilon\chi_b$, where the $\chi_b$ are unrelated sign patterns, and the labels are $Y=\chi_{b^{\star}}(X)$. The comparator gains about $\varepsilon$. After $n$ samples roughly $2^n$ wrong codewords remain consistent, so at a fresh input the Bayes prediction gains about $2^{-n}$. Placing one such codebook at each dyadic scale, on its own piece of the domain, gives a single class with entropy $O(\varepsilon^{-p})$. Taking the absolute convex hull keeps that entropy, as is typical for exponents above 2.

\section{Related work}\label{sec:related}

\runin{Multiclass omniprediction.} The closest work is the preprint of \citet{dewasurendra2026omni}, posted in December 2026. It has priority for the exponent $\beta(p)$ and for the lower-bound mechanism behind $2/(2p-1)$. Our results were obtained independently. There a learner outputs one forecast over $K\ge3$ outcomes and competes with the best of a fixed finite set of at least two forecasts, simultaneously under all Lipschitz losses that are strongly proper with a small fixed constant. The entropy of this class of losses is of order $\varepsilon^{-p}$ with $p=K-1$. Theorem 3 of the preprint shows that regret $\varepsilon$ takes $\varepsilon^{-\max\{1+p/2,\,p-1/2\}}$ samples up to logarithms, which is the rate $n^{-\beta(p)}$. The exponent $2/(p+2)$ in that setting goes back to a lower bound of \citet[Theorem 4.10]{rivkin2026} for Lipschitz proper losses. Without uniform strong propriety and for losses of Hölder type whose entropy grows like $\varepsilon^{-p}$ with $p>2$, Corollary 2 of the preprint places the sample complexity between $\varepsilon^{-(p-1)}$ and $\varepsilon^{-p}$, the exponents of RST's lower bound (24) and upper bound (14) for regression. When the distribution of the inputs is known, the exponent becomes $\max\{1+p/2,p-1\}$, an improvement from $K=5$ on, and the preprint also gives the trade-off when a finite number of unlabeled inputs is available.

The lower bound in Section~7.3 of the preprint is the decoy construction. There are $M\asymp\varepsilon^{-p}$ points and $n\asymp M\sqrt{\varepsilon}$ samples. Each point is frequent with probability $n/M$, in which case it has mass $1/n$ and an uninformative label. Otherwise it has mass $1/M$ and a hidden sign. At an observed point the posterior mean, weighted by mass, moves by order $n/M$ and the learner gains order $(n/M)^2$. The preprint removes the dependence through the total mass by Poissonization, where we reveal the types of the other points. The upper bounds differ. The preprint fixes a prior, follows the posterior forecast, and controls the remaining correlations on dyadic partitions of the simplex through the change that a further block of samples would cause. The minimax theorem then gives existence of a learner, with logarithmic losses. Our estimators are explicit, and Theorem~\ref{r6} has no logarithmic loss. The two settings also differ in scope. In the preprint the rich class is the family of losses, the loss is chosen after training, the comparators are few, $p$ is an integer and the hard instance is built for each $\varepsilon$. Here the loss is fixed, the comparator class is rich and fixed for all $n$, and $p>2$ is real. Neither set of results formally implies the other. The preprint has no counterpart of Corollaries~\ref{r3} and \ref{r4}, Proposition~\ref{r5} or Theorem~\ref{r12}.

\runin{Beyond entropy.} That structure beyond entropy matters in the non-Donsker regime is an old theme in well-specified estimation. \citet{birge1993} built a variant of a rough Hölder class on which global empirical risk minimization is suboptimal, and \citet{han2019} and \citet{kur2020} showed that further structure decides whether it is. Recently \citet[Theorem 2]{wang2026} showed that over Lipschitz functions on $[0,1]^D$ with $D>2$, Gaussian noise and a design density bounded above and below, least squares has worst-case risk of order $n^{-1/D}$, against the minimax rate $n^{-2/(D+2)}$. There the procedure changes and the minimax rate does not. In our setting the minimax rate itself moves. The closest statement in form is Corollary 4 of \citet{bilodeau2020}: minimax rates for sequential probability assignment with log loss ``cannot be characterized purely in terms of sequential entropy''. \citet{mendelson2002agnostic} tied agnostic squared-loss rates to the geometry of nonconvex classes.

\runin{Hölder classes.} For agnostic batch regression, \citet{gottlieb2011} bound the risk of Lipschitz regressors by uniform convergence, and \citet{hanneke2023near} study regression with $L_1$ loss under average Hölder smoothness, with a follow-up on efficient agnostic learning \citep{hanneke2023eff}. In our notation their agnostic upper bound is about $n^{-1/(p+2)}$ and their lower bound $n^{-1/(p+1)}$. In the well-specified model \citet{belkin2018} note that an optimal interpolating estimator lies outside the Hölder class. Piecewise constant fits on partitions under general design go back at least to \citet{binev2005}. Online, \citet{vovk2005wild} competed with irregular classes at rate $n^{-1/p}$, where his $p$ is the exponent of the modulus of convexity of the ambient Banach space, \citet{gaillard2015} introduced chaining over successive approximations, and Liautaud, Gaillard and Wintenberger obtained $n^{1-s/D}$ for Hölder classes on chaining trees \citep{liautaud2024} and later for Besov classes \citep{liautaud2025}. We borrow their tree and use it differently: nodes are grouped by estimated mass, heavy cells are fitted outright and the rest are shrunk.

\runin{Structured and multiscale classes.} \citet{gaiffas2008} prove agnostic oracle inequalities for aggregating a finite class and use them for adaptive estimation over anisotropic Besov spaces. \citet{wang2011} give minimax rates for aggregation over $\ell_q$ balls with $q\le1$, the sparse counterpart of the balls studied here. In the Gaussian sequence model, \citet{neykov2022} studies minimax rates under convex constraints, and \citet{jia2025ortho} compare the complexities of testing and estimation under orthosymmetric ones. Under misspecification in that model, \citet{bellec2015} bound minimax regret for monotone and convex regression, and \citet{fang2017} analyze the excess risk of constrained least squares. We are not aware of an earlier sharp agnostic rate under random design for these bodies when $p>2$.

\runin{General lower bounds from entropy.} \citet{jia2025gap} prove that the offset Rademacher complexity of any class whose gapped dimension grows like $\alpha^{-p}$ is of order at least $n^{p/(p+2)}$ up to logarithms, an analogue of the first branch of Corollary~\ref{r3}. They deduce a lower bound of the same order for transductive online regression over any class with that growth of the supremum-norm entropy, and state that the order $n^{(p-1)/p}$ can be obtained similarly. Their labels range over $[-2,2]$ for functions in $[-1,1]$. For sequential log loss, \citet[Theorem 11]{jia2025sqrt} prove $\Omega(n^{(p-1)/p})$ for any class with values in $[7/16,9/16]$ and sequential square-root entropy growing like $\varepsilon^{-p}$, a margin condition of the same kind as in Corollary~\ref{r4}. Corollaries~\ref{r3} and \ref{r4} concern batch regret and $L_2$ entropy inside a shared range, and Proposition~\ref{r5} shows that the restriction noted by Jia, Polyanskiy and Rakhlin is essential there.

\runin{Noise near the boundary.} \citet[Section~7]{yang1999} extract a local packing from global upper and lower bounds on entropy and apply Fano's inequality inside it. When the Kullback--Leibler divergence is at most of the order of the squared distance, this gives the classical balance $\varepsilon^{-p}\approx n\varepsilon^2$. For binary labels \citet{yang1999class} obtains that balance for classes that contain enough functions bounded away from both endpoints. The proof of Proposition~\ref{r5}(b) follows the scheme of Yang and Barron and measures divergence against a reference law whose probabilities are clipped at distance $\varepsilon$ from the endpoints. The divergence is then at most of order $\varepsilon$, and the balance $\varepsilon^{-p}\approx n\varepsilon$ results. The same critical scale $n^{-1/(p+1)}$ governs sequential probability assignment under log loss \citep{bilodeau2020}. For products of intervals on $\mathbb N$, \citet[Theorem 6.1]{zheng2026} determines the distribution-dependent rate through the widths of the intervals and the largest Bernoulli variance in each. Moving intervals of width $j^{-1/p}$ from the center to the edge changes that rate from $n^{-2/(p+2)}$ to $n^{-2/(p+1)}$ (Zheng, Section~6.1). The proof of that theorem gives uniform bounds in the well-specified model, using projected sample means. For misspecified laws Zheng relies on the eventual consistency of a histogram, which yields no bound uniform in the distribution.

\section{Limits and open problems}\label{sec:limits}

\runin{Size of the effect.} The gap $\beta(p)-1/p$ is largest at $p=3$, where it equals $1/15$. It is $1/28$ at $p=4$, about $0.015$ at $p=6$, and tends to zero both as $p\to2$ and as $p\to\infty$. On categorical inputs the advantage over proper estimators can appear at a few thousand samples, provided the constant $\gamma_0$ is chosen well (Appendix~\ref{sec:s53}). We have no principled rule for that choice, and we measured the effect only on the $\ell_p$ ball.

\runin{Sample size and constants on trees.} The lower bounds of Theorems~\ref{r12} and \ref{r2} are nonasymptotic. The upper bound of Theorem~\ref{r10} becomes informative only at enormous sample sizes. The estimator of Appendix~\ref{sec:s55} outputs zero until $n$ reaches about $10^{10}$ at $p=3$ and $10^{15}$ at $p=4$, and at that point its proved bound on categorical inputs is still more than a thousand times $n^{-\beta(p)}$. Table~\ref{tab:cross} gives the sample size beyond which each bound is smaller than $n^{-1/p}$.

\begin{table}[H]
\centering\small
\caption{Sample size beyond which each bound is smaller than $n^{-1/p}$.}\label{tab:cross}
\begin{tabular}{lrr}
\toprule
Upper bound compared with $n^{-1/p}$ & $p=3$ & $p=4$ \\
\midrule
$(1+\log n)\,n^{-\beta(p)}$, constant 1 & $10^{27}$ & $10^{60}$ \\
$(1+\log n)^3\,n^{-\beta(p)}$, constant 1 & $10^{108}$ & $10^{229}$ \\
Terms of the proof of Theorem~\ref{r10}, $B=1$, $d=2$ & $10^{54}$ & $10^{79}$ \\
\bottomrule
\end{tabular}
\end{table}

The last row adds up the terms in Appendix~\ref{sec:s57} with their explicit constants. These constants were chosen for a short proof, but the first two rows show that a single logarithm already pushes the crossover far beyond practical sizes. In Theorem~\ref{r10} that logarithm comes from adding the separate worst cases of the bands. We have not carried the rule of Theorem~\ref{r6} over to trees. Applied to residuals along a path, it couples the levels through their shared counts.

\runin{Design.} The lower bounds of Appendices~\ref{sec:well} and \ref{sec:decoy} and of Theorem~\ref{r12} put the mass on finitely many isolated points. The upper bound for Hölder classes holds for every design, but the rate under a bounded density may be faster. The decoy construction also relies on the learner not knowing the masses, since signals and decoys differ in mass. The case of a known design, which \citet{dewasurendra2026omni} answered for multiclass omniprediction, is studied for regression in separate work.

\runin{The hard class.} The class of Theorem~\ref{r12} is artificial, exists by a probabilistic argument, and is close to aggregation. A natural class with rate $n^{-1/p}$ would make the separation more informative.

\runin{Position of the class.} Corollaries~\ref{r3} and \ref{r4} and Proposition~\ref{r5} leave a gap. We do not know which condition on a convex class inside a shared range is both necessary and sufficient for $n^{-\beta(p)}$.

\runin{Scope.} The matching lower bound in Corollary~\ref{r8} needs convexity. Scalar $\ell_p$ balls are covered only for categorical inputs; Appendix~\ref{sec:schatten} explains why.

These limits suggest four questions, all about the setting of this paper in which the design is unknown to the learner.

\begin{enumerate}
\item
  Is there an intrinsic quantity, computable from $\mathcal F$, that determines the exponent of $V_n(\mathcal F)$? For convex symmetric classes with two-sided entropy the exponent, when it exists, lies between $1/p$ and $\beta(p)$. The quantity should reproduce Theorems~\ref{r7} and \ref{r12} and Corollary~\ref{r11}, and it would be convincing if it predicted an exponent strictly inside that interval for some class. A test case is a union of many candidate coordinate systems, for instance cubes spanned by the cells of many unrelated partitions, in the range beyond Proposition~\ref{r24}.
\item
  What are the rates for Hölder classes with $s>1$, where piecewise constant fits are too crude and piecewise polynomials can fail under general design \citep{binev2007}, for dictionaries that are not nested, and for coefficient $\ell_p$ balls with dense inputs?
\item
  Can an estimator for trees and Hölder classes attain $n^{-\beta(p)}$ without sample splitting and without logarithmic losses, as Theorem~\ref{r6} does on categorical inputs?
\item
  How does the rate depend on the approximation error for $p>3$, in the spirit of RST's Theorem 5?
\end{enumerate}

\runin{Formal verification.} Proofs in the Lean proof assistant check Theorem~\ref{r2} under Definition~\ref{r1}, including its explicit bound, together with Proposition~\ref{r15}, the decoy construction of Appendix~\ref{sec:lowerapp}, Theorem~\ref{r6}, both the lower and the upper bound of Theorem~\ref{r7} on the hyperrectangle, and Theorem~\ref{r12} with Lemmas~\ref{r22} and \ref{r23}. They prove the upper bound on $V_n$ in Theorem~\ref{r12} directly for that construction. They also check that the entropy of $\mathcal B_p$ is of order $\varepsilon^{-p}$ and conclude that two convex, centrally symmetric classes with the same entropy exponent have different minimax regret exponents. All other proofs in this paper are written arguments. The Lean proofs and the code for Appendix~\ref{sec:s53} accompany this paper as ancillary files in the \texttt{anc} folder of its source.

\section*{Use of AI tools}
The results, proofs, Lean formalization, numerical code and text of this paper were produced by AI agents working under the author's direction, primarily autonomous agents based on Grok~5. The author takes full responsibility for the content.

\bibliographystyle{plainnat}
\bibliography{refs}

\clearpage
\appendix
\titleformat{\section}{\large\bfseries}{Appendix \thesection.}{0.5em}{}

\section{Lower bounds from embedded cubes}\label{sec:lowerapp}

Both constructions draw the distribution from a finite prior over a parameter $\xi$ and choose a comparator $f_\xi\in\mathcal F$. Then $V_n(\mathcal F)\ge\mathbb E_\xi G(f_\xi)-\sup_{\hat f}\mathbb E_\xi G(\hat f)$.

\subsection{The well-specified lower bound}\label{sec:well}

\begin{proposition}[The well-specified lower bound]\label{r15}

If $\mathcal F$ embeds cubes with constant $\kappa$, then $W_n(\mathcal F)\ge\frac3{16}\kappa^2n^{-2/(p+2)}$ for all $n\ge1$.

\end{proposition}

This is the construction behind RST's (23); see also \citet{shamir2014}.

\begin{proof}

Let $M=\lceil n^{p/(p+2)}\rceil$ and $a=\kappa M^{-1/p}\le1/2$, let $\mu$ be uniform on $z_1,\dots,z_M$, draw i.i.d. uniform signs $\sigma_i$, and let $Y=\pm1$ with mean $a\sigma_i$ at $z_i$. Choose $f_\sigma\in\mathcal F$ with $f_\sigma(z_i)=a\sigma_i$ and define $\eta=f_\sigma$ off the support, so that $\eta\in\mathcal F$. The excess risk is $\frac1M\sum_i(\hat f(z_i)-a\sigma_i)^2$.

Condition on the inputs and let $N$ be the number of samples at $z_i$. Write $P_\pm$ for the laws of those labels under each sign. The Bayes risk at $z_i$ is
\[
a^2\sum_o\frac{2P_+(o)P_-(o)}{P_+(o)+P_-(o)}\ge a^2\sum_o\min(P_+,P_-)\ge\frac{a^2}2\Bigl(\sum_o\sqrt{P_+P_-}\Bigr)^2=\frac{a^2}2(1-a^2)^N,
\]
where the second step is the Cauchy--Schwarz inequality $(\sum\sqrt{P_+P_-})^2\le(\sum\min)(\sum\max)$ together with $\sum\max\le2$. The right side is at least $\frac{a^2}2(1-Na^2)$. Since $\mathbb EN\,a^2\le\frac14nM^{-(p+2)/p}\le\frac14$ and $M\le2n^{p/(p+2)}$, the risk is at least $\frac38a^2\ge\frac3{16}\kappa^2n^{-2/(p+2)}$.

\end{proof}

\subsection{The decoy construction}\label{sec:decoy}

Assume $p>3$ and $n\ge100$. The construction extends RST's (24). The mechanism of hiding signals among decoys was found earlier by \citet[Section~7.3]{dewasurendra2026omni} for multiclass omniprediction; we arrived at it independently.

\runin{Prior.} Let $k=0.1\kappa\,n^{-1/(2p-1)}\le0.05$, $M=\lceil n/(2k)\rceil$, $\pi=n/(2M)\in[0.998k,k]$ and $a=\kappa M^{-1/p}$. The filler point $z_0$ has weight 1 and label 0. Independently for each $i\in[M]$, the point $z_i$ is

\begin{itemize}
\item
  a \emph{decoy} with probability $\pi$, with weight $\omega_D=1/n$ and labels drawn i.i.d. uniformly from $\{-1,1\}$;
\item
  a \emph{signal} otherwise, with weight $\omega_S=k/n$, a uniform sign $\sigma_i$ and constant label $\sigma_i$.
\end{itemize}

Write $\xi_i$ for the type of $z_i$ together with its sign if it is a signal. Let $\omega_i$ be the weight of $z_i$, $\Omega=1+\sum_i\omega_i$ and $\mu(z_i)=\omega_i/\Omega$.

\runin{Comparator.} Take $f\in\mathcal F$ equal to $a\sigma_i$ on signals and 0 on decoys and on $z_0$. Let $U_S$ and $U_D$ be the total weights of signals and decoys. The gain of $f$ is $(2a-a^2)U_S/\Omega\ge aU_S/\Omega$. We have $\mathbb EU_S=M(1-\pi)k/n\in[0.45,0.51]$ and $\mathbb E\Omega=1.5+\mathbb EU_S$. Independence across points gives $\mathbb EU_S^2\le(\mathbb EU_S)^2+\omega_S\mathbb EU_S$, and since no point has both types, $\mathbb E[U_SU_D]\le\mathbb EU_S\,\mathbb EU_D$. Hence $\mathbb E[U_S\Omega]\le\mathbb EU_S(\mathbb E\Omega+\omega_S)$, and by Cauchy--Schwarz
\[
\mathbb E[U_S/\Omega]\ge\frac{(\mathbb EU_S)^2}{\mathbb E[U_S\Omega]}\ge\frac{0.45}{2.02}>0.2.
\]

As $M\le n/k$, the expected gain of the comparator is at least $0.2a\ge0.2\kappa(k/n)^{1/p}$.

\runin{Learner.} Any prediction at $z_0$ has gain at most 0. At $z_i$ the gain of a prediction $v$ is $\mu(z_i)(2v\eta_i-v^2)$. Fix $i$ and, in the manner of a side-information or genie argument, reveal to the learner the parameters $\xi_{-i}$ of all other points. Extra information can only raise the best expected gain at $z_i$, and we may sum these separate bounds over $i$ even though no single learner sees all the revelations.

Given $\xi_{-i}$, let $\Omega_0=1+\sum_{l\ne i}\omega_l$, $p_S=\omega_S/(\Omega_0+\omega_S)\le k/n$ and $p_D=\omega_D/(\Omega_0+\omega_D)\le1/n$, so that $p_S/p_D\le k(1+1/n)$. A sample that lands on $z_l$ with $l\ne i$ has likelihood $\omega_l/(\Omega_0+\omega_i)$ times a factor free of $\xi_i$. The likelihood ratio therefore depends on the whole sample $o$ only through the count $N$ at $z_i$ and the labels there.

Let $\alpha_o$ and $\delta_o$ be the joint probabilities of $o$ together with $z_i$ being a signal, and together with $z_i$ being a decoy. If $N\ge1$ and all labels at $z_i$ equal $\sigma$, the best expected gain for this $o$ is
\[
\max_v\ 2v\sigma p_S\alpha_o-v^2(p_S\alpha_o+p_D\delta_o)=\frac{(p_S\alpha_o)^2}{p_S\alpha_o+p_D\delta_o}.
\]

In every other case the posterior mean is 0 and so is the best gain. The expression is homogeneous of degree one and the ratio $\alpha_o/\delta_o$ depends only on $N$, so pooling outcomes with the same count and either common sign is exact:
\[
\mathrm{cap}_i=\sum_{N\ge1}\frac{p_S^2\alpha_N^2}{p_S\alpha_N+p_D\delta_N},\qquad
\begin{aligned}\alpha_N&=(1-\pi)\,\mathrm{Bin}(N;n,p_S),\\
\delta_N&=\pi\,\mathrm{Bin}(N;n,p_D)\,2^{1-N}.\end{aligned}
\]

For $N=1$ use $(1-p_D)^{n-1}\ge(1-1/n)^{n-1}\ge1/e$ to get
\[
\frac{p_S^2\alpha_1^2}{p_D\delta_1}\le e\,p_S(np_S)\frac{(p_S/p_D)^2}\pi\le2.81\,\frac{k^3}n.
\]

For $N\ge2$ the terms sum to at most $p_S\Pr(\mathrm{Bin}(n,p_S)\ge2)\le p_S(np_S)^2/2\le\frac12k^3/n$. Hence $\mathrm{cap}_i\le3.5k^3/n$ and $\sum_i\mathrm{cap}_i\le3.5Mk^3/n\le1.8k^2$.

\runin{Conclusion.} Our choice of $k$ gives $k^{(2p-1)/p}=(0.1\kappa)^{(2p-1)/p}n^{-1/p}\le0.014\,\kappa\,n^{-1/p}$, because $\kappa\le1/2$ and the exponent exceeds $5/3$. So $1.8k^2\le0.04\kappa(k/n)^{1/p}$ and $V_n(\mathcal F)\ge0.16\kappa(k/n)^{1/p}$, which is the explicit bound in Theorem~\ref{r2}.

\begin{proof}[Proof of Theorem~\ref{r2}]

For $p\le3$ use Proposition~\ref{r15} and $W_n\le V_n$. For $p>3$ and $n\ge100$, $(0.1\kappa)^{1/p}\ge(0.1\kappa)^{1/3}$. For $p>3$ and $n<100$ the exponents $2/(p+2)$ and $2/(2p-1)$ differ by less than 0.07, so Proposition~\ref{r15} loses at most a factor $100^{0.07}$.

\end{proof}

\subsection{From entropy to cubes}\label{sec:cubes}

Both constructions used the embedded cubes only through one cube of a given size. We record what they give in that form. Say that $\mathcal F$ \emph{fills the cube} $h+[-a,a]^{M+1}$ on distinct points $z_0,\dots,z_M$ if for every $v$ in this cube some $f\in\mathcal F$ has $f(z_i)=v_i$ for all $i$.

Suppose $\mathcal F$ fills $[-a,a]^{M+1}$ with $a\le1/2$. Running the proof of Proposition~\ref{r15} with amplitude $b=\min\{a,\frac12\sqrt{M/n}\}$ gives $\mathbb ENb^2\le1/4$ and therefore
\[
V_n(\mathcal F)\ge W_n(\mathcal F)\ge\tfrac38\min\{a^2,M/(4n)\}.
\]

Running the decoy construction for any $p$, any $n\ge100$ and any $0<k\le0.05$, with $M=\lceil n/(2k)\rceil$ and comparator amplitude $a$, gives
\[
V_n(\mathcal F)\ge0.2a-1.8k^2.
\]

Indeed $M\ge1000$, so $\pi\in[0.999k,k]$ and $\mathbb EU_S\in[0.475,0.5005]$, and every inequality before the conclusion of that construction continues to hold.

Following \citet{mendelson2003}, a set $\sigma\subset\mathcal X$ is $t$-\emph{shattered} by $\mathcal F$ if there is a level function $h_0$ on $\sigma$ such that for every $\sigma'\subset\sigma$ some $f\in\mathcal F$ satisfies $f\le h_0$ on $\sigma'$ and $f\ge h_0+t$ on $\sigma\setminus\sigma'$. The fat-shattering dimension $\mathrm{vc}(\mathcal F,t)$ is the largest size of such a set. Their Theorem 1 states that for classes bounded by $1$, every probability measure $\mu$ and $0<t<1$,
\[
\log N(\mathcal F,t,L_2(\mu))\le K\,\mathrm{vc}(\mathcal F,c_2t)\log(2/t)
\]
with absolute constants $K,c_2>0$. We may assume $c_2\le1$. For this work and for Rudelson and Vershynin below, our numbering follows the arXiv versions.

\begin{lemma}[Cubes in convex classes]\label{r16}

Let $\mathcal F$ be convex and let $\sigma$ be a finite set that is $t$-shattered with level $h_0$. Then $\mathcal F$ fills $h+[-\frac t3,\frac t3]^\sigma$ on $\sigma$, where $h=h_0+t/2$. If also $\mathcal F=-\mathcal F$, the same holds with $h=0$.

\end{lemma}

This is the interpretation of shattering for convex bodies that Mendelson and Vershynin give in their introduction, where their Corollary 2 extracts such cubes from entropy. The half-difference below is the argument they give in their Section~3 before the proof of Theorem 17, and their companion paper \citep{mendelson2002entropy} defines the dimension of a convex body directly through contained cubes. \citet[Proposition 9]{jia2025gap} give a constructive proof for the exact half-side $t/2$. We keep a slightly smaller cube so that no closedness is needed, and include the short proof.

\begin{proof}

Let $\mathcal C\subset\mathbb R^\sigma$ be the convex set of restrictions of $\mathcal F$ to $\sigma$. For each sign pattern $\epsilon$ choose $x_\epsilon\in\mathcal C$ with $\epsilon_i(x_{\epsilon,i}-h_i)\ge t/2$ for all $i$. In the symmetric case replace $x_\epsilon$ by $(x_\epsilon-x_{-\epsilon})/2\in\mathcal C$ and $h$ by $0$, which preserves these inequalities. If some $y$ with $\lVert y-h\rVert_\infty\le t/2$ lay outside the closure of $\mathcal C$, a separating vector $u\ne0$ would satisfy $\langle u,y-h\rangle>\sup_{x\in\mathcal C}\langle u,x-h\rangle$. With $\epsilon_i=\mathrm{sign}(u_i)$ the right side is at least $\frac t2\lVert u\rVert_1$, which is at least the left side. So the closure of $\mathcal C$ contains $h+[-\frac t2,\frac t2]^\sigma$, and a convex set in $\mathbb R^\sigma$ contains the interior of its closure.

\end{proof}

\runin{Sizes of the cubes.} Under the one-sided hypothesis, for each $\varepsilon<\min(\varepsilon_0,1/2)$ some $\mu$ has $\log N(\mathcal F,\varepsilon,L_2(\mu))\ge\frac12c_0\varepsilon^{-p}$, so $\mathrm{vc}(\mathcal F,c_2\varepsilon)\ge c_0\varepsilon^{-p}/(2K\log(2/\varepsilon))$. Fix $c_1\in(0,1]$ with $c_0(3c_1/c_2)^{-p}\ge8K$ and set $a(M)=c_1(M\log(2eM))^{-1/p}$. At $\varepsilon_M=3a(M)/c_2$ we have $\log(2/\varepsilon_M)=\log(2c_2/(3c_1))+\frac1p\log(M\log(2eM))$. For all $M$ beyond a threshold $M_0$ this is at most $2\log(2eM)$, and also $\varepsilon_M<\min(\varepsilon_0,1/2)$ and $a(M)\le1/2$. Then $\mathrm{vc}(\mathcal F,3a(M))\ge c_0(3c_1/c_2)^{-p}M/(4K)\ge M+1$. Subsets of shattered sets are shattered, so for every $M\ge M_0$ there are $M+1$ points shattered at scale $3a(M)$.

The same argument works if $H$ is replaced by the entropy under any family of probability measures, for instance empirical measures on samples of arbitrary size. RST's $H_2$, which fixes the sample size at $n$, is at most of order $n\log(1/\varepsilon)$. The hypothesis therefore cannot hold for $H_2$ at a fixed $n$, and $H_2$ need not certify the roughly $n^{1+1/(2p-1)}$ points that the decoy construction uses.

\runin{Removing the logarithm.} Assume two-sided entropy. First, $\mathrm{vc}(\mathcal F,s)\le C's^{-p}$ for all $s>0$. If $d$ points are $s$-shattered, the Gilbert--Varshamov selection used in the proof of Corollary~\ref{r8} gives $2^{0.18d}$ sign patterns at Hamming distance at least $d/4$. Witnesses for two of them differ by at least $s$ on a quarter of the points, so they are at distance at least $s/2$ in $L_2$ of the uniform measure on these points. Hence $0.12d\le H(\mathcal F,s/5)\le C_0(5/s)^p$.

Next let $D(\mathcal F,t)$ be the logarithm of the largest number of members of $\mathcal F$ at pairwise distance at least $t$ in $L_2(\mu)$, maximized over finitely supported $\mu$. A maximal such family is a cover, so $D(\mathcal F,t)\ge c_0t^{-p}$ for $t\le\varepsilon_0$. Lemma 6.2 of \citet{rudelson2004}, applied with their parameter $a=3$, gives absolute constants $K',c'>0$ with
\[
D(\mathcal F,t)\le K'\sum_{j\ge0}4^j\,\mathrm{vc}(\mathcal F,c'3^jt).
\]

The following deduction adapts the proof of their Theorem 6.3, which sums this series geometrically under a polynomial bound on $\mathrm{vc}$. Since $3^p>9$, the terms with $j\ge J$ contribute at most $K'C'(c't)^{-p}\sum_{j\ge J}(4/9)^j$, which is below $\frac12c_0t^{-p}$ for a fixed $J$ depending on $p$, $c_0$ and $C_0$. As $\mathrm{vc}$ is nonincreasing, the remaining terms are at most $K'4^J\,\mathrm{vc}(\mathcal F,c't)$. Thus $\mathrm{vc}(\mathcal F,c't)\ge c''t^{-p}$ for $t\le\varepsilon_0$, and for a suitable $\kappa\in(0,1/2]$ and every $M\ge1$ there are $M+1$ points shattered at scale $3\kappa M^{-1/p}$.

\begin{proof}[Proof of Corollary~\ref{r3}]

Lemma~\ref{r16} supplies centered cubes of half-side $a(M)$ on $M+1$ points. In the two-sided case $a(M)=\kappa M^{-1/p}$ for all $M\ge1$, so $\mathcal F$ embeds cubes with constant $\kappa$ and Theorem~\ref{r2} applies.

In the one-sided case take $n$ large. With $M=\lceil(n(\log n)^{-2/p})^{p/(p+2)}\rceil$, both $M/n$ and $a(M)^2/c_1^2$ are of order $(n\log n)^{-2/(p+2)}$, so the first bound above gives $V_n\ge c\,c_1^2(n\log n)^{-2/(p+2)}$. For $p\le3$ we have $2/(p+2)=\beta(p)$, so this is the claimed bound. If $p>3$, let $\theta=(c_1/40)^{p/(2p-1)}$, $k=\theta(n\log n)^{-1/(2p-1)}$ and $M=\lceil n/(2k)\rceil\le n/k$. For large $n$ we have $k\le0.05$, $M\ge M_0$ and $2eM\le n^3$, so $a(M)\ge c_1(3n\log n/k)^{-1/p}\ge\frac12c_1(k/(n\log n))^{1/p}$. By the choice of $\theta$, $k^2=\frac{c_1}{40}(k/(n\log n))^{1/p}\le a(M)/20$, and the second bound gives $V_n\ge0.1\,a(M)\ge c\,(n\log n)^{-2/(2p-1)}$.

\end{proof}

\begin{proof}[Proof of Corollary~\ref{r4}]

Let $\mathcal F$ fill $h+[-a,a]^{M+1}$ on $z_0,\dots,z_M$, so that $\lvert h_i\rvert\le1-\delta$. Build either prior on an abstract centered cube of the same half-side $a\le1/2$. Carry each of its distributions to the points $z_i$ by replacing the label $y$ at $z_i$ with $h_i+\delta y\in[-1,1]$ and the comparator value $v$ with $h_i+\delta v$, which the filled cube realizes. Given an estimator for the transported problem, clip its prediction at $z_i$ to $[h_i-\delta,h_i+\delta]$, which does not increase the loss because $\eta(z_i)$ lies in that interval, and map back by $v\mapsto(v-h_i)/\delta$. Excess risks are differences of squared distances to $\eta$ and so scale by exactly $\delta^2$. Hence $V_n(\mathcal F)$ is at least $\delta^2$ times either bound for $(M,a)$. Combine the bounds as in the proof of Corollary~\ref{r3}; in the two-sided case the same combination with $a(M)=\kappa M^{-1/p}$ and without the factor $\log n$ gives $c\,n^{-\beta(p)}$ for large $n$, and monotonicity of $V_n$ in $n$ extends it to all $n$.

\end{proof}

Less than a uniform margin suffices. It is enough that at each scale, in at least one shattered set of near-maximal size, a fixed fraction of the points have centers in $[-1+\delta,1-\delta]$.

\subsection{The edge of the range}\label{sec:edge}

\begin{proof}[Proof of Proposition~\ref{r5}(b)]

We use the local packing scheme of \citet[Section~7]{yang1999}.

\runin{Local packing.} Let $A=\max\{1,(4C_0/c_0)^{1/p}\}$ and $0<\varepsilon\le\min\{\varepsilon_0,1/2\}$. Choose $\mu$ with $\log N(\mathcal F,\varepsilon,L_2(\mu))\ge\frac34c_0\varepsilon^{-p}$ and take all norms in $L_2(\mu)$. A maximal subset of $\mathcal F$ whose members are pairwise more than $\varepsilon$ apart is a cover of radius $\varepsilon$, so it has at least $N(\mathcal F,\varepsilon,L_2(\mu))$ members. Cover $\mathcal F$ by at most $\exp(C_0(A\varepsilon)^{-p})\le\exp(\frac14c_0\varepsilon^{-p})$ balls of radius $A\varepsilon$. One of these balls contains $K$ members $f_1,\dots,f_K$ of the subset with $\log K\ge\frac12c_0\varepsilon^{-p}$. Put $h=f_1$, so that $\lVert f_k-h\rVert\le2A\varepsilon$ for every $k$.

\runin{Information.} Under $P_k$ the input has law $\mu$ and $Y=\pm1$ with $\Pr(Y=1\mid X=x)=u_k(x)=(1+f_k(x))/2$, so that $\eta=f_k\in\mathcal F$. Let $Q$ be the law with the same marginal and with probability $q(x)=\min\{1-\varepsilon,\max\{\varepsilon,(1+h(x))/2\}\}$. Clipping moves $(1+h)/2$ by at most $\varepsilon$, whence $\lVert u_k-q\rVert\le(A+1)\varepsilon$, and $q(1-q)\ge\varepsilon(1-\varepsilon)\ge\varepsilon/2$. Bounding the Kullback--Leibler divergence by the $\chi^2$ divergence,
\[
D(P_k^n\,\|\,Q^n)=n\,D(P_k\,\|\,Q)\le n\int\frac{(u_k-q)^2}{q(1-q)}\,d\mu\le2(A+1)^2n\varepsilon.
\]
Draw $k$ uniformly from $[K]$ and let $S$ be a sample from $P_k^n$. The mutual information satisfies $I(k;S)\le\frac1K\sum_kD(P_k^n\,\|\,Q^n)$, and an independent random seed of the estimator does not increase it.

\runin{Fano's inequality.} Put $\varepsilon=bn^{-1/(p+1)}$ with $b=(c_0/(16(A+1)^2))^{1/(p+1)}$. Then $I(k;S)\le\frac18c_0\varepsilon^{-p}\le\frac14\log K$. For all $n\ge n_0$, with $n_0$ depending only on $p$, $c_0$, $C_0$ and $\varepsilon_0$, we have $\varepsilon\le\min\{\varepsilon_0,1/2\}$ and $\log K\ge4\log2$. Given an estimator $\hat f$, let $\hat k$ minimize $\lVert\hat f-f_k\rVert$. By Fano's inequality $\Pr(\hat k\ne k)\ge1-(I(k;S)+\log2)/\log K\ge\frac12$. On this event $\lVert\hat f-f_k\rVert\ge\varepsilon/2$. The excess risk averaged over $k$ is therefore at least $\varepsilon^2/8=\frac18b^2n^{-2/(p+1)}$. For $n<n_0$ use $W_n(\mathcal F)\ge W_{n_0}(\mathcal F)\ge\frac18b^2n_0^{-2/(p+1)}n^{-2/(p+1)}$, since an estimator may ignore part of its sample.

\end{proof}

\begin{proof}[Proof of Proposition~\ref{r5}(a)]

The map sending $g$ to $f(j)=1-\frac12(j^{-1/p}-g(j))$ is affine and halves all distances, which gives convexity and the identity for the entropy. The net in the supremum norm behind RST's entropy bound (22) bounds the entropy of $\mathcal B_p$ from above, and one ball suffices for $\varepsilon\ge1$. For the lower bound put uniform mass on $[M]$ and apply the Gilbert--Varshamov selection to the vectors $(\pm M^{-1/p})_{j\le M}$. Thus $\mathcal F^+$ satisfies the hypothesis of part (b) with constants depending only on $p$, and part (b) gives the lower bound.

\runin{Estimator.} Measure distances from the upper end of the range. Let $Z=1-Y\in[0,2]$, and at the point $j$ write $a=j^{-1/p}$ and $t=1-\eta(j)$. A comparator predicts $g=1-f(j)\in[0,a]$, the best choice is $g^{\star}=\min\{t,a\}$, and a prediction $\hat g$ has excess risk $e(\hat g)=(\hat g-t)^2-(g^{\star}-t)^2$ per unit mass. Let $N$ be the number of samples at $j$ and $U$ the mean of their values of $Z$. Predict $\hat g=a$ if $N\le1/a$ and $\hat g=\min\{a,\max\{0,U\}\}$ otherwise. The output $\hat f=1-\hat g$ lies in $\mathcal F^+$.

\runin{Excess at one point.} Condition on $N$. We claim $\mathbb E[e(\hat g)\mid N]\le24\min\{a^2,a/(N+1)\}$. If $N\le1/a$, then $e(a)\le a^2$ and $a^2(N+1)\le a+a^2\le2a$. Now let $N>1/a$, so that $N\ge2$, $a/(N+1)<a^2$ and $\mathrm{Var}(U)\le\mathbb E[Z^2\mid X=j]/N\le2t/N$.

If $t\le2a$, then $e(\hat g)\le(U-t)^2$ pointwise. For $t\le a$ this holds because projection onto $[0,a]$ does not increase the distance to $t$. For $t>a$ and $U\ge a$ the excess is zero, and for $t>a>U$ we have $(t-U)^2-e(U)=(t-a)^2$. Hence the conditional excess is at most $2t/N\le4a/N$.

If $t>2a$, the excess is zero unless $U<a$, and then $e(U)=(a-U)(2t-a-U)\le2ta$. By Chebyshev's inequality and $t-a>t/2$,
\[
\Pr(U<a\mid N)\le\frac{2t}{N(t-a)^2}\le\frac8{Nt},
\]
so the conditional excess is at most $16a/N\le24a/(N+1)$.

\runin{Summation.} If $j$ has mass $w_j$, then $N\sim\mathrm{Bin}(n,w_j)$ and $w_j\,\mathbb E\frac1{N+1}=(1-(1-w_j)^{n+1})/(n+1)\le1/n$. With $M=\lceil n^{p/(p+1)}\rceil$ the expected excess risk is at most
\[
\frac{24}n\sum_{j\le M}j^{-1/p}+24M^{-2/p}\le\frac{24p}{p-1}\,\frac{M^{1-1/p}}n+24M^{-2/p}\le C_p\,n^{-2/(p+1)}.
\]

\end{proof}

\runin{Reading RST's remark.} After (24) RST write that this lower bound ``holds, up to logarithmic factors, for any class satisfying the entropy growth $\Omega(\varepsilon^{-p})$'', and omit the proof. We use the electronic reprint of the journal version. In their setting labels, predictions and members of $\mathcal F$ share the range $[0,1]$, and their Remark 4 extends the results to other intervals shared in the same way. The class $\frac12(1+\mathcal F^+)$ is admissible there and has the entropy of their class in Theorem 7 up to a factor $2$ in scale. Taken literally, the remark therefore fails for $p>3$, where $2/(p+1)>1/(p-1)$. At $p=3$ the two exponents agree, so for classes with two-sided entropy Proposition~\ref{r5}(b) proves the remark without further conditions. For $2<p<3$ our example leaves the question open, and for such classes Proposition~\ref{r5}(b) gives the weaker bound $n^{-2/(p+1)}$.

A more charitable reading allows the labels to go a fixed distance beyond the range of the class. Several things suggest that this is close to what the authors had in mind. Their own class is centered in the interval and the proof of (24) moves $\eta$ by $1/4$ to either side of that center. And Theorem 2 of \citet{rakhlin2014}, from the same period, claims a lower bound up to logarithms ``for any class $\mathcal F$ of uniformly bounded functions'' and proves it in Lemma 9 with responses bounded by $4$ for functions in $[-1,1]$. Their longer version \citep{rakhlin2015} verifies the corresponding condition, after its Lemma 8, for functions in $[-B/2,B/2]$ when labels lie in $[-B,B]$.

When this distance is as wide as the range of the class, with labels in $[-3,3]$ for functions in $[-1,1]$, the remark holds for every class, convex or not. Let $x_1,\dots,x_d$ be $t$-shattered with centers $h_i=h_0(x_i)+t/2\in[-1,1]$, let $\mu$ be uniform on them and let the label at $x_i$ be the constant $h_i+2\sigma_i\in[-3,3]$ for i.i.d. uniform signs. Measure gains relative to the function $h$. The witness for $\sigma$ has $z_i=\sigma_i(f(x_i)-h_i)\in[t/2,2]$ and gains $4z_i-z_i^2\ge t$ at each point. The learner gains at most $0$ in expectation at unseen points and at most $4$ elsewhere, in total at most $4n/d$. With $d=\lceil8n/t\rceil$ the excess risk is at least $t/2$. The estimate $\mathrm{vc}(\mathcal F,t)\gtrsim t^{-p}/\log(1/t)$ permits $t\asymp(n\log n)^{-1/(p-1)}$. This is the scheme of RST's (24) combined with fat shattering. When the margin is small compared with the overshoot of the witnesses, the gapped dimension of Jia, Polyanskiy and Rakhlin, which controls that overshoot and agrees with fat shattering up to logarithms (their Proposition 3), is the natural substitute.

Inside a shared range the remark, and the stronger bound $n^{-\beta(p)}$, hold for the convex classes of Corollaries~\ref{r3} and \ref{r4}. We conclude that the remark needs an unstated condition on the position of the class, of a kind two of its authors used elsewhere, and for $p>3$ Proposition~\ref{r5} shows that this condition is indispensable.

\section{Shrinkage estimators}\label{sec:shrink}

Appendices~\ref{sec:s51} to~\ref{sec:s53} treat categorical inputs. From Appendix~\ref{sec:s54} on we build the estimator for trees.

\subsection{Proof of Theorem~\ref{r6}}\label{sec:s51}

\begin{bareproof}

One observation moves the prediction by $\gamma$, and an input seen $1/\gamma^2$ times is fitted in full. Equivalently $\hat f(x)=S_x/\max\{N_x,\sqrt{N_x}/\gamma\}$. Write $\tau(N)=\min\{1,\gamma\sqrt N\}$, $R=n^{-\beta(p)}$ and $\beta=\beta(p)$. Sums run over points of mass $w_x=\mu(x)>0$. Inside formulas for one point we drop the index and write $\bar z=nw$ for the expected count.

\runin{Gain at one point.} Given $N\ge1$, $\mathbb E\hat f=\tau\eta$ and $\mathbb E\hat f^2=\tau^2(\eta^2+(v-\eta^2)/N)$, where $v=\mathbb E[Y^2\mid X=x]\le1$. Hence
\[
\mathbb E[2\hat f\eta-\hat f^2]\ge\rho\eta^2-\omega,\qquad\rho=\mathbb E[2\tau(N)-\tau(N)^2],\quad\omega=\mathbb E[\tau(N)^2/N;\ N\ge1]\le\gamma^2.
\]

The noise terms sum to $\sum_xw_x\omega_x\le\gamma^2\le R$. The total expected gain is at least $-\gamma^2$ and $G(f)\le1$, so the excess risk is at most $2$ and we may assume that $n$ exceeds any fixed constant.

\runin{Retention.} Three bounds on $\rho$ are used.

\begin{itemize}
\item
  If $\bar z<1$, then $\rho\ge\gamma\Pr(N\ge1)\ge\gamma(1-e^{-\bar z})\ge\gamma\bar z/2$.
\item
  If $\bar z\ge1$, then $\rho\ge\frac12\tau(\bar z)$. Indeed $\tau$ is concave with $\tau(0)=0$, so $\tau(N)\ge\tau(\bar z)\min\{N,\bar z\} /\bar z$, and $\mathbb E\min\{N,\bar z\}=\bar z-\frac12\mathbb E\lvert N-\bar z\rvert\ge\bar z-\frac12\sqrt{\bar z}\ge\bar z/2$.
\item
  If $\bar z\ge2/\gamma^2$, then $1-\rho=\mathbb E(1-\tau(N))^2\le\Pr(N<\bar z/2)\le e^{-\bar z/8}$.
\end{itemize}

\runin{Deficit at one point.} For $f\in\mathcal F$ put $F=\lvert f(x)\rvert /B$, $c=w\lvert\eta\rvert$ and $q=\rho/w$, and let $d_x=w(2f\eta-f^2)-w\rho\eta^2\le2BFc-qc^2$. Then $d_x\le B^2F^2/q$ and $d_x\le2BFc\le2B^2Fc$, and also $d_x\le w(1-\rho)\eta^2\le w(1-\rho)$. The excess risk is at most $\gamma^2+\sup_f\sum_xd_x$. The vector $(F_x)$ has weak $\ell_p$ norm at most $1$, and $\ell_p$ norm at most $1$ when $f$ lies in the unit $\ell_p$ ball and $B=1$. We give the summation for both norms. The second has smaller constants and is the one behind the experiments.

\runin{Heavy points, $\bar z\ge2/\gamma^2$.} They contribute at most $\exp(-1/(4\gamma^2))\le\exp(-n^\beta/4)\le C_pR$.

\runin{Light points, $\bar z<1$.} Here $q\ge Q=\gamma n/2=(\gamma_0/2)n^{1-\beta/2}$. Since $\beta\le2/(2p-1)$ we have $(1-\beta/2)/(p-1)\ge\beta$, so $Q^{-1/(p-1)}\le CR$.

For the $\ell_p$ norm let $\vartheta=1/(p-1)$, so that $(1+\vartheta)/p=\vartheta$. Then
\[
d_x/B^2\le(F^2/Q)^\vartheta(2Fc)^{1-\vartheta}\le2Q^{-\vartheta}(F^p)^\vartheta c^{1-\vartheta}\le2Q^{-\vartheta}\bigl(\vartheta F^p+(1-\vartheta)c\bigr),
\]
and summing gives at most $2Q^{-1/(p-1)}$. For the weak norm sort the light points by decreasing $F$, so that $F_i\le i^{-1/p}$, and let $i_0=Q^{p/(p-1)}\ge1$. Then $B^{-2}\sum_id_i\le Q^{-1}\sum_{i\le i_0}i^{-2/p}+2i_0^{-1/p}\sum_ic_i\le(\frac p{p-2}+2)Q^{-1/(p-1)}$.

\runin{Middle points, $1\le\bar z<2/\gamma^2$.} Let $\alpha=(n\gamma^2)^{-1/2}$. Here $w<2\alpha^2$ and $1/q\le\max\{2w,2\alpha\sqrt w\}\le3\alpha\sqrt w$, so $d_x\le3B^2g_x$ with $g_x=\min\{\alpha F^2\sqrt w,Fw\}$. Let $E(p)=\min\{2/p,1/(p-2)\}$, which equals $2/p$ exactly when $p\le4$. Then $\alpha^{2E(p)}\le CR$, because $(1-\beta)\frac2p\ge\beta$ is equivalent to $\beta\le\frac2{p+2}$ and $(1-\beta)\frac1{p-2}\ge\beta$ to $\beta\le\frac1{p-1}$.

For the $\ell_p$ norm and $p\ge4$ let $\vartheta=1/(p-2)\le1/2$. Then $g\le(\alpha F^2\sqrt w)^{2\vartheta}(Fw)^{1-2\vartheta}=\alpha^{2\vartheta}(F^p)^\vartheta w^{1-\vartheta}$, using $(1+2\vartheta)/p=\vartheta$. If $p<4$, then $\sqrt w\le(2\alpha^2)^{1/2-(p-2)/p}w^{(p-2)/p}$, so $g\le2\alpha^{4/p}(F^p)^{2/p}w^{1-2/p}$. In both cases the inequality between arithmetic and geometric means gives $\sum_xg_x\le2\alpha^{2E(p)}$.

For the weak norm sort the middle points so that $F_i\le i^{-1/p}$, assume $\alpha\le1/2$, and use $\alpha i^{-2/p}\sqrt w\le Tw+\alpha^2i^{-4/p}/(4T)$ for $T>0$. In each case below $\sum_iTw_i\le T$.

\begin{itemize}
\item
  If $p>4$, let $T=\alpha^{2/(p-2)}$ and $I=T^{-p}$. For $i>I$, $g_i\le Tw_i$. For $i\le I$ the remainders sum to at most $C_p\alpha^2I^{1-4/p}/T=C_p\alpha^2T^{3-p}=C_pT$.
\item
  If $p<4$, let $T=\alpha^{4/p}$ and $I=\alpha^{-2}$. For $i\le I$, $g_i\le2\alpha^2i^{-2/p}$, summing to at most $C_p\alpha^2I^{1-2/p}=C_pT$. For $i>I$ the remainders sum to at most $C_p\alpha^2I^{1-4/p}/T=C_pT$.
\item
  If $p=4$, let $T=\alpha$ and $I=\alpha^{-4}$ and argue as for $p>4$. Now $\sum_{i\le I}\alpha^2/(4Ti)\le\alpha(1+4\log(1/\alpha))$. This logarithm is harmless, since here $\alpha\asymp n^{-5/14}$ while $R=n^{-2/7}$.
\end{itemize}

Adding the three regions and the noise proves the theorem.

\end{bareproof}

For the $\ell_p$ ball at $p=3$ with $\gamma_0=0.8$, the three leading terms of this proof add up to about $12\,n^{-2/5}$ for large $n$.

\subsection{Proofs of Theorem~\ref{r7} and Corollary~\ref{r8}}\label{sec:s52}

\begin{proof}[Proof of Theorem~\ref{r7}]

Both classes satisfy $\lVert f\rVert_{p,\infty}\le1$, so Theorem~\ref{r6} with $B=1$ and $\gamma_0=1$ gives the upper bound. Both embed cubes with $\kappa=1/2$ at $z_i=i$ and $z_0=M+1$, which gives the lower bound.

It remains to bound the entropy of the $\ell_p$ ball. Fix $\mu$ and $0<\varepsilon<1$, order the points of positive mass so that their masses satisfy $w_1\ge w_2\ge\cdots$, and let $M=\lceil\varepsilon^{-p}\rceil$. Since $w_i\le1/i$, Hölder's inequality with exponent $p/(p-2)$ shows that the points $i>M$ contribute at most $C_pM^{-2/p}\le C_p\varepsilon^2$ to $\lVert f\rVert^2_{L_2(\mu)}$. Set the net to zero there. Split the points $i\le M$ into blocks $\{2^{j-1},\dots,2^j-1\}$, truncating at $M$. Put $J=1+\lfloor\log_2 M\rfloor$. In block $j$ the vectors $(\sqrt{w_i}f(i))_i$ lie in a Euclidean ball of radius $\varrho_j=\sqrt2\,2^{-j/p}$ and dimension at most $2^{j-1}$. Cover that ball at radius $r_j=\varepsilon\sqrt{\varepsilon/\varrho_j}$ with at most $(1+2(\varrho_j/\varepsilon)^{3/2})^{2^{j-1}}$ centers. Since $\varrho_J\asymp_p\varepsilon$ and $\varrho_j=2^{(J-j)/p}\varrho_J$, the squared error on these blocks is at most $\sum_{j=1}^J r_j^2=\varepsilon^3\sum_{j=1}^J\varrho_j^{-1}\le C_p\varepsilon^2$, and the logarithm of the number of centers is at most $C_p\sum_{j=1}^J2^j(1+J-j)\le C_p M$. Rescaling $\varepsilon$ by a constant gives $H(\mathcal F,\varepsilon)\le C_p\varepsilon^{-p}$.

\end{proof}

\begin{proof}[Proof of Corollary~\ref{r8}]

Suppose $f\in\mathcal F$ has $\lvert f\rvert\ge a>0$ on $M$ points, and let $\mu$ be uniform on them. A Hamming ball of radius $M/4$ in $\{-1,1\}^M$ contains at most $2^{0.82M}$ points, so the greedy Gilbert--Varshamov selection yields at least $2^{0.18M}$ sign patterns at pairwise Hamming distance at least $M/4$. The corresponding sign flips of $f$ are pairwise at $L_2(\mu)$ distance at least $a$. Hence $N(\mathcal F,a/3,L_2(\mu))\ge2^{0.18M}$ and $0.12M\le C_0(3/a)^p$. It follows that $\lVert f\rVert_{p,\infty}\le3(9C_0)^{1/p}$. Apply Theorem~\ref{r6} with $B=\max\{1,3(9C_0)^{1/p}\}$ and $\gamma_0=1$. For the lower bound, flipping all signs shows $\mathcal F=-\mathcal F$. The argument of Corollary~\ref{r3} under two-sided entropy uses the upper bound on entropy only for uniform measures on finite sets, so it applies here.

\end{proof}

\subsection{Behavior at realistic sample sizes}\label{sec:s53}

We now evaluate the estimator of Theorem~\ref{r6} on the unit $\ell_p$ ball. By the formulas for one point, for every $\nu>0$,
\[
\sup_P\Bigl(\mathbb EL(\hat f)-\inf_fL(f)\Bigr)\le\nu+\sup_{w\in(0,1],\ a,F\in[0,1]}\Bigl(2Fa-F^2-\rho(w)a^2+\omega(w)-\nu F^p/w\Bigr)_+,
\]
where the bracket bounds the excess risk per unit mass at a point $x$ of mass $w$, less a charge $\nu F^p/w$, $a=\lvert\eta(x)\rvert$, $F=\lvert f(x)\rvert$, and $\rho(w)$ and $\omega(w)$ are the retention and noise at that point. We bound the inner supremum from above on about $3000$ cells in $w$ and $800$ cells in $F$, maximizing over $a$ exactly, and minimize over $\nu$. Up to floating-point error the result is an upper bound valid for every distribution. The comparison is with the lower bound for proper estimators in Corollary~\ref{r13}.

\begin{table}[H]
\centering\small
\caption{Computed upper bound on the worst-case regret of the estimator of Theorem~\ref{r6} on the unit $\ell_p$ ball with $\gamma_0=0.8$, and the lower bound for proper estimators.}\label{tab:num}
\begin{tabular}{rrrrrr}
\toprule
$p$ & $n$ & \begin{tabular}[b]{@{}r@{}}Upper bound\\for $\hat f$\end{tabular} & \begin{tabular}[b]{@{}r@{}}In units of\\$n^{-\beta(p)}$\end{tabular} & \begin{tabular}[b]{@{}r@{}}Lower bound,\\proper\end{tabular} & Ratio \\
\midrule
2.5 & $10^2$ & 0.113 & 0.88 & 0.101 & 1.116 \\
2.5 & $10^3$ & 0.0398 & 0.86 & 0.0408 & 0.974 \\
2.5 & $10^4$ & 0.0143 & 0.86 & 0.0163 & 0.876 \\
2.5 & $10^5$ & 0.00512 & 0.85 & 0.00651 & 0.786 \\
\midrule
3 & $10^2$ & 0.159 & 1.00 & 0.159 & 0.998 \\
3 & $10^3$ & 0.0629 & 1.00 & 0.0756 & 0.833 \\
3 & $10^4$ & 0.0250 & 0.99 & 0.0354 & 0.705 \\
3 & $10^5$ & 0.00984 & 0.98 & 0.0165 & 0.595 \\
\midrule
4 & $10^2$ & 0.289 & 1.08 & 0.275 & 1.049 \\
4 & $10^3$ & 0.151 & 1.09 & 0.160 & 0.939 \\
4 & $10^4$ & 0.0776 & 1.08 & 0.0921 & 0.843 \\
4 & $10^5$ & 0.0398 & 1.07 & 0.0524 & 0.760 \\
\midrule
6 & $10^2$ & 0.493 & 1.14 & 0.461 & 1.069 \\
6 & $10^3$ & 0.340 & 1.19 & 0.331 & 1.025 \\
6 & $10^4$ & 0.229 & 1.22 & 0.234 & 0.980 \\
6 & $10^5$ & 0.153 & 1.24 & 0.163 & 0.936 \\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:num} uses $\gamma_0=0.8$. Across three decades of $n$ the normalized bound changes by less than 10\% for each $p$. For $p\in\{2.5,3,4\}$ it lies below the lower bound for proper estimators at $n=10^3$ and beyond, and for $p=6$ from $n=10^4$.

\runin{Dependence on the constant.} We chose $\gamma_0=0.8$ after looking at computations of the same kind, and the onset near $n=10^3$ depends on that choice. Table~\ref{tab:gamma} gives the same ratio for other constants.

\begin{table}[H]
\centering\small
\caption{Ratio of the two bounds in Table~\ref{tab:num} for other values of $\gamma_0$.}\label{tab:gamma}
\begin{tabular}{rrrrr}
\toprule
$\gamma_0$ & $n$ & $p=2.5$ & $p=3$ & $p=4$ \\
\midrule
0.6 & $10^3$ & 0.806 & 0.890 & 0.998 \\
0.6 & $10^4$ & 0.711 & 0.744 & 0.907 \\
0.6 & $10^5$ & 0.639 & 0.626 & 0.825 \\
\midrule
0.8 & $10^3$ & 0.974 & 0.833 & 0.939 \\
0.8 & $10^4$ & 0.876 & 0.705 & 0.843 \\
0.8 & $10^5$ & 0.786 & 0.595 & 0.760 \\
\midrule
0.9 & $10^3$ & 1.117 & 0.891 & 0.932 \\
0.9 & $10^4$ & 1.015 & 0.762 & 0.838 \\
0.9 & $10^5$ & 0.910 & 0.653 & 0.760 \\
\midrule
1.0 & $10^3$ & 1.294 & 0.997 & 1.004 \\
1.0 & $10^4$ & 1.182 & 0.858 & 0.909 \\
1.0 & $10^5$ & 1.061 & 0.741 & 0.827 \\
\bottomrule
\end{tabular}
\end{table}

At $p=3$ and $p=4$ every constant in this range gives a ratio below $1$ from $n=10^4$ on. At $p=2.5$ the outcome is sensitive: with $\gamma_0=1$ the bound is about a third larger than with $\gamma_0=0.8$ and stays above the proper lower bound even at $n=10^5$, while $\gamma_0=0.6$ does better than our choice. Theorem~\ref{r6} guarantees an eventual advantage for every fixed $\gamma_0$, but where it begins is a matter of constants. The exponents alone move slowly: at $p=3$, going from $n=10^3$ to $n=10^5$ lowers $n^{-\beta(p)}/n^{-1/p}$ by 26\%. The proved constant of about $12$ in Appendix~\ref{sec:s51} is also far above the computed values, so the guarantees in these tables rest on the numerical bound.

\runin{Comparison with empirical risk minimization.} We simulated the empirical risk minimizer over the $\ell_p$ ball on uniform designs with $M\le40n$ points and a common $\lvert\eta\rvert\in[0.1,1]$, using $\gamma_0=0.8$ for our estimator. Dividing its worst case by the worst case of our estimator over uniform designs gives $1.19$, $1.41$, $1.64$ at $p=3$ and $1.07$, $1.16$, $1.26$ at $p=4$, for $n=10^2$, $10^3$ and $10^4$. Dividing instead by the upper bound over all distributions gives $1.05$, $1.26$, $1.49$ and $0.97$, $1.09$, $1.21$, so the comparison at $n=100$ is inconclusive. The worst case for empirical risk minimization always had noiseless labels on roughly $4$ to $7$ times $n$ points on our coarse grid. These are comparisons of worst cases. On a well-specified instance with $p=3$, $n=1000$ and $M=100$, empirical risk minimization does better, $0.037$ against $0.045$.

\subsection{Two elementary lemmas for trees}\label{sec:s54}

On a tree the counts along a path overlap and the corrections interact. We return to fixed shrinkage factors for groups of nodes, chosen from masses estimated on a separate part of the sample.

\begin{lemma}[Support function of the weak norm ball]\label{r17}

Let $\lVert\theta\rVert_{p,\infty}\le1$, $C_1=\sqrt{p/(p-2)}$ and $C_2=C_1+2$.

(a) If $r_0\ge0$ is real and $c$ has at most $r_0$ nonzero entries, then $\langle\theta,c\rangle\le C_1r_0^{1/2-1/p}\lVert c\rVert_2$.

(b) For every $c$, $\langle\theta,c\rangle\le C_2\lVert c\rVert_1^{1-2/p}\lVert c\rVert_2^{2/p}$.

\end{lemma}

\begin{proof}

By rearrangement $\langle\theta,c\rangle\le\sum_kk^{-1/p}c_{k}^{\star}$, and $\sum_{k\le r_0}k^{-2/p}\le C_1^2r_0^{1-2/p}$ for every real $r_0\ge0$. Part (a) follows by Cauchy--Schwarz. For (b) assume $c\ne0$, let $\varrho=(\lVert c\rVert_1/\lVert c\rVert_2)^2\ge1$ and $k_0=\lfloor\varrho\rfloor\in(\varrho/2,\varrho]$. The terms with $k\le k_0$ contribute at most $C_1\varrho^{1/2-1/p}\lVert c\rVert_2$, and the remaining terms at most $k_0^{-1/p}\lVert c\rVert_1\le2\varrho^{-1/p}\lVert c\rVert_1$. Both quantities are multiples of $\lVert c\rVert_1^{1-2/p}\lVert c\rVert_2^{2/p}$.

\end{proof}

\begin{lemma}[Shrinkage by a fixed factor]\label{r18}

Let $b,\Lambda,\nu>0$ and $\alpha\in(0,1)$. Put $\gamma=\alpha/(1-\alpha)$, $\Phi=b^{1+\gamma}\Lambda^\gamma$, $\Psi=\nu/\Lambda$ and $u=\min\{1,(\Phi/\Psi)^{1/(2+\gamma)}\}$. Then for all $A\ge0$
\[
bA^\alpha-\frac{(2u-u^2)A-u^2\nu}\Lambda\le2\Phi+2\,\Phi^{\frac2{2+\gamma}}\Psi^{\frac\gamma{2+\gamma}}.
\]

For $\alpha=1/2$ the right side is $2b^2\Lambda+2(b^2\Lambda)^{2/3}(\nu/\Lambda)^{1/3}$. For $\alpha=1/p$ it is $2b^{p/(p-1)}\Lambda^{1/(p-1)}+2b^{2p/(2p-1)}(\Lambda\nu)^{1/(2p-1)}$.

\end{lemma}

\begin{proof}

Since $u\le1$, $2u-u^2\ge u$. For $q>0$ the map $A\mapsto bA^\alpha-qA$ is positive only for $A<(b/q)^{1/(1-\alpha)}$, so it is at most $b^{1+\gamma}q^{-\gamma}$. With $q=u/\Lambda$ the left side is at most $\Phi u^{-\gamma}+\Psi u^2$. If $u<1$ both terms equal $\Phi^{2/(2+\gamma)}\Psi^{\gamma/(2+\gamma)}$. If $u=1$ then $\Psi\le\Phi$.

\end{proof}

The factor $u$ does not depend on $A$. Shrinking blocks of coefficients in this linear way is blockwise Stein estimation \citep{cavalier2001,cai2009}. Those methods estimate the factor from the data and measure risk against the truth. Here the factor is set in advance and the loss is measured against a comparator.

\subsection{The tree estimator}\label{sec:s55}

Split the sample into three parts of size $m=\lfloor n/3\rfloor$. Let $R=m^{-\beta(p)}$, $\lambda_{\mathrm{top}}=1/(mR)$, $\lambda_0=100\log m/m$, and $\lambda_j=2^{-j}\lambda_{\mathrm{top}}$ for $j\ge1$. If $m<\max(100,d)$ or $\lambda_1<2\lambda_0$, output the zero function. Otherwise let $J=\max\{j\ge1:\lambda_j\ge2\lambda_0\}$.

\runin{Step 1: masses, on part 1.} Let $\hat w_v$ be the empirical frequency of $S_v$. A node is \emph{heavy} if it is the root or $\hat w_v\ge\lambda_{\mathrm{top}}$, and \emph{light} otherwise. Ancestors of heavy nodes are heavy. The \emph{cell} of a heavy node $v$ is $S_v$ minus the sets of its heavy children. The cells partition $\mathcal X$, and each light set lies inside one cell. Assign each light node to the group $(\mathrm{lev}(v),j)$ if $\hat w_v\in[\lambda_j,2\lambda_j)$ for some $1\le j\le J$, and to the group $(\mathrm{lev}(v),0)$ otherwise. We call the groups with $j\ge1$ \emph{bands} and those with $j=0$ \emph{tails}.

\runin{Step 2: base, on part 2.} On each cell, $\hat g$ is the mean label of the samples of part 2 that fall in the cell, or 0 if there are none. This is a partitioning estimate, or regressogram \citep{gyorfi2002}.

\runin{Step 3: corrections, on part 3.} For each light node let $h_v=\frac1m\sum_i(Y_i-\hat g(X_i))\mathbf 1\{X_i\in S_v\}$. For every group set $\nu=2/m$. In band $j$ take $\ell_j=4\lambda_j$, $b_j=2BC_1\lambda_j^{-(1/2-1/p)}$ and $\alpha=1/2$. In a tail take $\ell_0=8\lambda_0$, $b_0=3BC_2$ and $\alpha=1/p$. Compute $u_j$ from Lemma~\ref{r18} with $\Lambda=d\,\ell_j$ and set $t_j=u_j/(d\,\ell_j)$.

\runin{Step 4: output.} Return the projection onto $[-1,1]$ of $\hat g+\sum_{v\ \mathrm{light}}t(v)h_v\mathbf 1_{S_v}$, where $t(v)$ is the factor of the group containing $v$.

Only nodes hit by the sample carry nonzero terms, so the estimator is a finite object even when the tree is infinite.

\subsection{Analysis of the tree estimator}\label{sec:s56}

\begin{lemma}[Estimated masses]\label{r19}

Assume the estimator runs. Let $w_v=\mu(S_v)$. With probability at least $1-m^{-2}$, every node satisfies $\lvert\hat w_v-w_v\rvert\le\frac12\max(w_v,\lambda_0)$. Call this event $\mathcal E$.

\end{lemma}

\begin{proof}

Let $Z\sim\mathrm{Bin}(m,w)$, $\bar z=mw$ and $z_0=m\lambda_0$. We use the standard bounds $\Pr(Z\le(1-\xi)\bar z)\le e^{-\xi^2\bar z/2}$, $\Pr(Z\ge\bar z+x)\le e^{-x^2/(2\bar z+x)}$ and $\Pr(Z\ge x)\le(e\bar z/x)^x$. If $w\ge\lambda_0$, a deviation of $\bar z/2$ has probability at most $2e^{-\bar z/10}$. If $\lambda_0/8\le w<\lambda_0$, a deviation of $x=z_0/2$ has probability at most $e^{-z_0/8}+e^{-z_0/10}$. At most $8d/\lambda_0\le dm$ nodes fall in these two cases. If $w<\lambda_0/8$, only an upward deviation is possible, with probability at most $(2ew/\lambda_0)^{z_0/2}\le(2ew/\lambda_0)(e/4)^{z_0/2-1}$, and $\sum_vw_v\le d$. With $z_0=100\log m$ and $d\le m$ the total is below $m^{-2}$.

\end{proof}

On $\mathcal E$ the following hold. A node in band $j$ has $w_v\ge\lambda_0$, since otherwise $\hat w_v<\frac32\lambda_0$, and therefore $w_v\in[\frac23\lambda_j,4\lambda_j]$. A node in a tail has $w_v<8\lambda_0$, because $\lambda_J<4\lambda_0$. Heavy nodes other than the root have $w_v\ge\frac23\lambda_{\mathrm{top}}$, and light nodes have $w_v<2\lambda_{\mathrm{top}}$. Each band $(l,j)$ has at most $1/\lambda_j$ nodes. There are at most $1.5\,d\,mR$ heavy nodes, using $mR\ge400\log m$ whenever the estimator runs.

\begin{lemma}[Error of the base]\label{r20}

Let $g^{\star}$ equal the conditional mean of $Y$ on each cell, and 0 on cells of mass zero. Let $\mathrm{err}=\lVert\hat g-g^{\star}\rVert^2_{L_2(\mu)}$. Given part 1, $\mathbb E\,\mathrm{err}\le3\,(\#\text{cells})/m$.

\end{lemma}

\begin{proof}

In a cell of mass $w>0$ containing $N$ samples, the variance of $Y$ is at most 1 and $\lvert g^{\star}\rvert\le1$. The contribution of the cell is at most $w\,\mathbb E[\mathbf 1_{N\ge1}/N]+w(1-w)^m\le2w\,\mathbb E\frac1{N+1}+\frac1{em}\le\frac3m$.

\end{proof}

\begin{lemma}[Decomposition]\label{r21}

Fix parts 1 and 2. Let $r^{\star}=Y-g^{\star}(X)$, $r=Y-\hat g(X)$, $\delta=\hat g-g^{\star}$, $c_v=\mathbb E[r\mathbf 1_{S_v}]$ and $e_v=\mathbb E[\delta\mathbf 1_{S_v}]$. If $f$ is coded by $\theta$ under $\mu$, then

\end{lemma}
\[
L(\hat g)-L(f)\le\mathrm{err}+2\tau+2\sum_{v\ \mathrm{light}}\theta_v(c_v+e_v).
\]

\begin{proof}

The residual $r^{\star}$ is orthogonal to every function that is constant on cells. This includes $g^{\star}$, $\delta$ and $\mathbf 1_{S_v}$ for heavy $v$. Thus $L(\hat g)=L(g^{\star})+\mathrm{err}$ and
\[
L(g^{\star})-L(f)=2\mathbb E[fr^{\star}]-\mathbb E(f-g^{\star})^2\le2\sum_{v\ \mathrm{light}}\theta_v\mathbb E[r^{\star}\mathbf 1_{S_v}]+2\tau\lVert r^{\star}\rVert_2.
\]

Finally $\lVert r^{\star}\rVert_2\le1$ and $\mathbb E[r^{\star}\mathbf 1_{S_v}]=c_v+e_v$.

\end{proof}

\subsection{Proof of Theorem~\ref{r10}}\label{sec:s57}

\begin{bareproof}

\runin{Fallback and bad events.} When the estimator outputs zero its excess risk is at most 1. This happens only for $n\le n_0(p)$ or $d>m$, and in both cases the claimed bound exceeds 1 once $C_p$ is large enough. Off $\mathcal E$, or when $\mathrm{err}>1$, the excess risk is at most 4. These events contribute at most $4m^{-2}+4\,\mathbb E[\mathrm{err};\mathcal E]$.

Now condition on parts 1 and 2, assuming $\mathcal E$ and $\mathrm{err}\le1$. Then $\mathbb Er^2=\mathbb E(r^{\star})^2+\mathrm{err}\le2$. Note also that $\lambda_{\mathrm{top}}^{2/p}=m^{-2(1-\beta(p))/p}\le R$.

\runin{Error propagated from the base.} On one level the light sets are disjoint and $\delta$ is constant on each, so $e_v=w_v\delta_v$. Over that level $\lVert(e_v)\rVert_1\le\mathbb E\lvert\delta\rvert\le\sqrt{\mathrm{err}}$ and $\lVert(e_v)\rVert_2^2\le2\lambda_{\mathrm{top}}\mathrm{err}$. By Lemma~\ref{r17}(b) the level contributes to $2\sum_v\theta_ve_v$ at most
\[
2BC_2\sqrt{\mathrm{err}}\,(2\lambda_{\mathrm{top}})^{1/p}\le\mathrm{err}+2B^2C_2^2R.
\]

\runin{Gain of the corrections.} For a group $\mathcal G$ let $A_{\mathcal G}=\sum_{v\in\mathcal G}c_v^2$ and $h^{\mathcal G}=\sum_{v\in\mathcal G}h_v\mathbf 1_{S_v}$, and write $\ell_{\mathcal G}$, $u_{\mathcal G}$, $t_{\mathcal G}$ for its parameters. Then $\mathbb Eh_v=c_v$, so $\mathbb E[r\,h^{\mathcal G}]=A_{\mathcal G}$, and
\[
\mathbb E\lVert h^{\mathcal G}\rVert^2\le\sum_{v\in\mathcal G}w_v\Bigl(c_v^2+\tfrac1m\mathbb E[r^2\mathbf 1_{S_v}]\Bigr)\le\ell_{\mathcal G}(A_{\mathcal G}+\nu).
\]

Groups on one level are disjoint, so $\lVert\sum_{\mathcal G}t_{\mathcal G}h^{\mathcal G}\rVert^2\le d\sum_{\mathcal G}t_{\mathcal G}^2\lVert h^{\mathcal G}\rVert^2$. Before clipping, the expected reduction in risk is therefore at least
\[
\sum_{\mathcal G}\Bigl(2t_{\mathcal G}A_{\mathcal G}-d\,t_{\mathcal G}^2\ell_{\mathcal G}(A_{\mathcal G}+\nu)\Bigr)=\sum_{\mathcal G}\frac{(2u_{\mathcal G}-u_{\mathcal G}^2)A_{\mathcal G}-u_{\mathcal G}^2\nu}{d\,\ell_{\mathcal G}}.
\]

Clipping onto $[-1,1]$ does not increase the loss.

\runin{Comparator by group.} In band $j$, Lemma~\ref{r17}(a) with $r_0=1/\lambda_j$ gives $2\sum_{v\in\mathcal G}\theta_vc_v\le b_jA_{\mathcal G}^{1/2}$. In a tail, $\sum_{v\in\mathcal G}\lvert c_v\rvert\le\mathbb E\lvert r\rvert\le\sqrt2$, and since $2\cdot2^{1/2-1/p}<3$, Lemma~\ref{r17}(b) gives at most $b_0A_{\mathcal G}^{1/p}$. Neither bound depends on $f$.

\runin{Combination.} Let $\Delta_j$ be the bound of Lemma~\ref{r18} for a group with index $j$. Fix any $f\in\mathcal F$. Lemma~\ref{r21} and the bounds on the comparator give $L(\hat g)-L(f)\le(1+d)\,\mathrm{err}+2dB^2C_2^2R+2\tau+\sum_{\mathcal G}b_{\mathcal G}A_{\mathcal G}^{\alpha_{\mathcal G}}$, where $b_{\mathcal G}$ and $\alpha_{\mathcal G}$ are the parameters of the group. The right side does not depend on $f$, so it also bounds $L(\hat g)-\inf_fL(f)$. Subtract the expected gain of the corrections and apply Lemma~\ref{r18} in each group:
\[
\mathbb E\Bigl[L(\hat f)-\inf_fL(f)\mid \text{parts 1, 2}\Bigr]\le(1+d)\,\mathrm{err}+2dB^2C_2^2R+2\tau+d\sum_{j=0}^J\Delta_j.
\]

\runin{Summation.} For $j\ge1$, $\Phi_j=16B^2C_1^2d\,\lambda_j^{2/p}$ and $\Psi_j=1/(2d\lambda_jm)$. The geometric series gives $\sum_j\Phi_j\le C_pB^2dR$. Next, $\Phi_j^{2/3}\Psi_j^{1/3}\le C_pB^2d\,m^{-1/3}\lambda_j^{(4-p)/(3p)}$. There are $J\le2\log m$ bands, and the largest of these terms is at an endpoint. At $\lambda_{\mathrm{top}}$ the product without constants is $(\lambda_{\mathrm{top}}^{2/p})^{2/3}(m\lambda_{\mathrm{top}})^{-1/3}\le R$. At the lower end $\lambda_j\ge1/m$, and when $p>4$ the product is at most $m^{-4/(3p)}\le R$. For the tail,
\[
\Delta_0\le C_pB^2\Bigl[(d\lambda_0)^{1/(p-1)}+(d\lambda_0/m)^{1/(2p-1)}\Bigr].
\]

The inequality $1/(p-1)>\beta(p)$ is strict, so $(\log m)^{1/(p-1)}m^{-1/(p-1)}\le C_pR$. Also $d^{1/(p-1)}\le d$. Altogether $\sum_j\Delta_j\le C_pB^2d(1+\log m)R$.

Finally $\mathbb E[\mathrm{err};\mathcal E]\le4.5\,dR$ by Lemma~\ref{r19} and Lemma~\ref{r20}, and $\tau=1/n$. Taking expectations over parts 1 and 2 completes the proof.

\end{bareproof}

\subsection{Proof of Corollary~\ref{r11}}\label{sec:s58}

\begin{proof}[Proof of Corollary~\ref{r11}, upper bound]

Use the tree of dyadic cubes in $[0,1]^D$ up to level $d_1=\lceil\log_2(n)/s\rceil$, assigning boundary points consistently. Let $\bar f_v$ be the Lebesgue average of $f$ over $S_v$, $\theta_{\mathrm{root}}=\bar f_{\mathrm{root}}$ and $\theta_v=\bar f_v-\bar f_{\mathrm{parent}(v)}$. Along each path the coefficients telescope to the average over the leaf, which differs from $f$ by at most $2^{-d_1s}\le1/n$ at every point. This uniform bound is what covers arbitrary designs.

Level $l\ge1$ has $2^{Dl}$ nodes, each with $\lvert\theta_v\rvert\le2^{-(l-1)s}$. For $t\le1$ the number of nodes with $\lvert\theta_v\rvert\ge t$ is at most $1+\sum_{2^{(l-1)s}\le1/t}2^{Dl}\le2^{D+2}t^{-p}$, and for $t>1$ it is zero. So $\lVert\theta\rVert_{p,\infty}\le B$ with $B=2^{s+2/p}\in(1,4)$. Apply Theorem~\ref{r10} with $d=d_1+1=O(\log n/s)$.

\end{proof}

\begin{proof}[Proof of Corollary~\ref{r11}, lower bound]

Given $M$, take the least $l$ with $2^{Dl}\ge M+1$ and let $z_0,\dots,z_M$ be distinct centers of dyadic cubes of side $2^{-l}$, so that their mutual distances are at least $2^{-l}$. Put $a=\frac12 2^{-ls}$. For prescribed values $v_i\in[-a,a]$ the McShane--Whitney extension $f(x)=\min\{1,\min_i(v_i+\lvert x-z_i\rvert_\infty^s)\}$ lies in $\mathcal F$, because $t\mapsto t^s$ is subadditive and $f$ takes values in $[-a,1]$. It satisfies $f(z_i)=v_i$ because $\lvert v_i-v_{i'}\rvert\le2^{-ls}$. Since $2^{Dl}<2^D(M+1)\le2^{D+1}M$, we have $a\ge\frac12 2^{-(D+1)/p}M^{-1/p}\ge\frac18M^{-1/p}$. Thus $\mathcal F$ embeds cubes with $\kappa=1/8$, and Theorem~\ref{r2} applies.

\end{proof}

The same argument applies to any other fixed system of nested sets, such as an unbalanced or anisotropic tree, provided the hypotheses of Theorem~\ref{r10} hold: the coefficients lie in a weak $\ell_p$ ball and, for the exponent to survive, the number of levels is polylogarithmic in $n$.

\section{A convex class on which the old rate is necessary}\label{sec:slowapp}

\runin{Construction.} Fix $p>2$. For each integer $j\ge4$ let $M_j=2^j$, $\varepsilon_j=M_j^{-1/p}$ and $n_j=M_j/2$, and let $\mathcal X_j$ be a set of $2^{3j+6}$ points. The domain $\mathcal X$ is the disjoint union of the $\mathcal X_j$. For $b\in[2^{M_j}]$ choose a \emph{codeword} $\chi_b:\mathcal X_j\to\{-1,1\}$ and let
\[
\mathcal F_j=\{x\mapsto\varepsilon_j\chi_b(x)\mathbf 1_{\mathcal X_j}(x):\ b\in[2^{M_j}]\}.
\]

Let $\mathcal F=\bigcup_{j\ge4}\mathcal F_j\cup\{0\}$ and let $\overline{\mathcal F}$ be the closure of its absolute convex hull under pointwise convergence. The codewords are part of the class and are known to the learner. The index $n_j$ only names the sample size at which scale $j$ is used.

\begin{lemma}[One codebook]\label{r22}

There is a choice of codewords on $\mathcal X_j$ such that $V_{n_j}(\mathcal F_j)\ge\frac34\varepsilon_j$ and any two distinct members of $\mathcal F_j$, of which there are $2^{M_j}$, are at distance at least $\varepsilon_j$ in $L_2(\mu_j)$, where $\mu_j$ is uniform on $\mathcal X_j$.

\end{lemma}

\begin{proof}

Drop the index $j$ and write $N=2^M$. Draw all values $\chi_b(x)$ independently and uniformly, and call the outcome $\omega$. Given $\omega$, draw $b^{\star}$ uniformly from $[N]$, let $X\sim\mu_j$ and $Y=\chi_{b^{\star}}(X)$. The comparator $\varepsilon\chi_{b^{\star}}$ has gain $2\varepsilon-\varepsilon^2\ge\varepsilon$.

\runin{Bayes gain.} For a training sample $S$ and a test pair $(X,Y)$ let $\hat y=\mathbb E[Y\mid S,X,\omega]$. Given $S$, $X$ and $\omega$, a prediction $v$ has expected gain $\hat y^2-(v-\hat y)^2$. So every estimator, randomized or informed of $\mu_j$, has expected gain at most $\Gamma(\omega)=\mathbb E[\hat y^2\mid\omega]=\mathbb E[Y\hat y\mid\omega]$. Let the version space $\mathcal C$ be the set of $b$ with $\chi_b(X_i)=Y_i$ for all $i\le n$. The inputs do not depend on $b^{\star}$, so the posterior is uniform on $\mathcal C$ and $\hat y=\lvert\mathcal C\rvert^{-1}\sum_{b\in\mathcal C}\chi_b(X)$.

Let $\mathcal D$ be the event that $X_1,\dots,X_n,X$ are all distinct. A union bound over pairs gives $\Pr(\mathcal D^c)\le(n+1)^2/2^{3j+7}\le1/(128M)\le\varepsilon/16$, using $\varepsilon\ge M^{-1/2}$. Off $\mathcal D$ we use $Y\hat y\le1$.

\runin{Averaging over codebooks.} On $\mathcal D$, condition on $b^{\star}$, the inputs and $\chi_{b^{\star}}$. This fixes the labels. Condition further on the values of all codewords at the training inputs, which fixes $\mathcal C$. For each $b\ne b^{\star}$ in $\mathcal C$ the value $\chi_b(X)$ is still a fair coin, so $\mathbb E[\mathbf 1_{\mathcal D}Y\hat y]=\mathbb E[\mathbf 1_{\mathcal D}/\lvert\mathcal C\rvert]$. Under the first conditioning alone, $\lvert\mathcal C\rvert=1+Z$ with $Z\sim\mathrm{Bin}(N-1,q)$ and $q=2^{-n}$. Therefore
\[
\mathbb E\Bigl[\frac1{1+Z}\Bigr]=\frac{1-(1-q)^N}{Nq}\le\frac{2^n}N=2^{-M/2}\le\frac\varepsilon{16},
\]
and $\mathbb E_\omega\Gamma(\omega)\le\varepsilon/8$. By Markov's inequality $\Pr_\omega(\Gamma(\omega)>\varepsilon/4)\le1/2$.

\runin{Separation.} This is the random coding argument behind the Gilbert--Varshamov bound. For fixed $b\ne b'$ the number of points of $\mathcal X_j$ at which $\chi_b$ and $\chi_{b'}$ differ is binomial with $\lvert\mathcal X_j\rvert=64M^3$ trials and success probability $1/2$. By Hoeffding's inequality it is below $\lvert\mathcal X_j\rvert /4$ with probability at most $e^{-8M^3}$. A union bound over fewer than $4^M$ pairs fails with probability below $1/4$. When two codewords differ on at least a quarter of $\mathcal X_j$, the corresponding functions are at $L_2(\mu_j)$ distance at least $\varepsilon$.

Hence some $\omega$ has both $\Gamma(\omega)\le\varepsilon/4$ and all pairs separated. For this $\omega$, $V_n(\mathcal F_j)\ge\frac34\varepsilon$.

\end{proof}

\begin{lemma}[Entropy of the hull]\label{r23}

For any choice of codewords, $H(\overline{\mathcal F},\varepsilon)\le C_p\varepsilon^{-p}$ for all $\varepsilon>0$.

\end{lemma}

Absolute convex hulls are known to preserve entropy exponents above 2 (\citealp{carl1999,steinwart2000}; see (2.4) and Theorem 2.3 in \citet{carl2012}). We give a direct proof by Maurey's empirical method so that the constant is visibly independent of $\mu$.

\begin{proof}

Every function in $\overline{\mathcal F}$ is bounded by $\varepsilon_4<1$, so one ball covers any radius $\varepsilon\ge3$. For $\varepsilon<3$ fix $\mu$, put $\rho=\varepsilon/3\in(0,1)$, and take all norms in $L_2(\mu)$. It suffices to cover the finite combinations $g=\sum_j\vartheta_jg_j$ with $\vartheta_j\ge0$, $\sum_j\vartheta_j\le1$ and $g_j\in\mathrm{conv}(\mathcal F_j\cup-\mathcal F_j)$, because pointwise limits on a countable set are sequential limits and hence $L_2(\mu)$ limits by dominated convergence.

Scales with $\varepsilon_j\le\rho$ contribute at most $\rho$ in norm. Drop them. Let $J$ be the number of remaining scales, so $J\le p\log_2(1/\rho)$. If $J=0$, the ball around zero suffices. Otherwise, for each remaining $j$ let $T_j=\lceil\varepsilon_j^2/\rho^2\rceil$ and let $\bar g_j$ be the average of $T_j$ i.i.d. draws from $\mathcal F_j\cup-\mathcal F_j$ with mean $g_j$, independently across scales. Then $\mathbb E\lVert\sum_j\vartheta_j(g_j-\bar g_j)\rVert^2\le\sum_j\vartheta_j^2\varepsilon_j^2/T_j\le\rho^2$, so some realization has error at most $\rho$. Round each $\vartheta_j$ down to a multiple of $\rho/(J\varepsilon_j)$. This costs at most $\rho$ in total and leaves at most $1+J\varepsilon_j/\rho$ choices per scale. The resulting net has radius $3\rho=\varepsilon$ and log-cardinality at most
\[
\sum_{j:\varepsilon_j>\rho}\Bigl[\Bigl(\frac{\varepsilon_j^2}{\rho^2}+1\Bigr)(M_j+1)\log2+\log\Bigl(1+\frac J\rho\Bigr)\Bigr]\le C_p\rho^{-p},
\]
since $\varepsilon_j^2M_j=M_j^{1-2/p}$ grows geometrically up to $M_j<\rho^{-p}$.

\end{proof}

\begin{proof}[Proof of Theorem~\ref{r12}]

Choose the codewords by Lemma~\ref{r22} at every scale. For $n\ge8$ take the $j\ge4$ with $n_j/2<n\le n_j$, so that $M_j<4n$. A distribution on $\mathcal X_j$ is a distribution on $\mathcal X$ with the same risks. By monotonicity in $n$ and in the class,
\[
V_n(\overline{\mathcal F})\ge V_n(\mathcal F)\ge V_{n_j}(\mathcal F_j)\ge\tfrac34(4n)^{-1/p}\ge\tfrac14n^{-1/p}.
\]

For either class, the expected excess risk of an empirical risk minimizer is at most twice the expected uniform deviation of the empirical risk. Symmetrization, contraction and RST's entropy integral (32), evaluated as in (41), bound this by $C_pn^{-1/p}$ (compare RST's Table 1). Both classes are compact in the product topology, the only accumulation point of $\mathcal F$ being $0\in\mathcal F$, so a minimizer exists.

For the lower bound on entropy let $0<\varepsilon\le\varepsilon_4/3$ and take the largest $j$ with $\varepsilon_j\ge3\varepsilon$. Then $\varepsilon_j<3\cdot2^{1/p}\varepsilon$. In $L_2(\mu_j)$ a ball of radius $\varepsilon$ contains at most one member of $\mathcal F_j$, so $H(\mathcal F,\varepsilon)\ge M_j\log2\ge c_p\,\varepsilon^{-p}$ with $c_p=\frac12 3^{-p}\log2$.

\end{proof}

\runin{Relation to aggregation.} At a single scale, Lemma~\ref{r22} is model-selection aggregation with $N=2^{2n}$ candidates of amplitude $\varepsilon$. The optimal rate of aggregation is of order $\log N/n$ \citep{tsybakov2003}, capped by the size of the available gain. Here $\log N$ exceeds $n$ and the cap is active. What turns this into an answer to RST is the stacking of scales and the passage to the convex hull, which together produce one fixed convex class meeting their entropy hypothesis at every scale. The construction is nonconstructive and plainly artificial.

The same aggregation machinery shows that a moderate number of candidate structures is harmless.

\begin{proposition}[Unions of classes]\label{r24}

For any classes $\mathcal G_1,\dots,\mathcal G_I$, $V_{2n}\bigl(\bigcup_{i\le I}\mathcal G_i\bigr)\le\max_iV_n(\mathcal G_i)+8\log I/n$.

\end{proposition}

This is progressive mixture, or mirror averaging, after sample splitting \citep{catoni2004,juditsky2008}. RST use the same device for unions of convex classes in Remark 2 after their Theorem 1.

\begin{proof}

On the first half of the sample train one estimator $\hat g_i$ for each class, within a tolerance $\epsilon>0$ of $V_n(\mathcal G_i)$. On the second half run exponential weights over the $\hat g_i$ with learning rate $1/8$ and output the average of the $n$ mixtures. For predictions and labels in $[-1,1]$ the squared loss is exp-concave, that is, $v\mapsto e^{-(v-y)^2/8}$ is concave, so the cumulative regret against each fixed $\hat g_i$ is at most $8\log I$. Each mixture is fitted on past data only, so its expected loss on the next sample is its risk. By convexity of the loss, the averaged predictor has expected risk at most $\min_i\mathbb EL(\hat g_i)+8\log I/n$. Compare with a class containing a near-minimizer over the union and let $\epsilon\to0$.

\end{proof}

Consequently, for each $n$, a union of $I_n$ classes covered by Theorem~\ref{r10} has $V_{2n}$ at most of order $n^{-\beta(p)}$ up to logarithms as long as $\log I_n=O(n^{1-\beta(p)})$.

\section{Proper estimators and online learning}\label{sec:restrapp}

\subsection{Proper estimators}\label{sec:proper}

RST call an estimator with values in $\mathcal F$ a \emph{selector} and state without proof that selectors cannot beat $n^{-1/p}$. The bound follows from the proof of Theorem 13 of \citet{liang2015} (Theorem 17 in the COLT version), applied with the estimator's range equal to $\mathcal F$ and their parameter $c=1$. The argument originates in Lemma 84 of the thesis of \citet{sridharan2012} for linear loss.

For a finite set $Q\subset\mathcal X$ let $R^o(Q,\mathcal F)=\mathbb E_\sigma\sup_{f\in\mathcal F}\lvert Q\rvert^{-1}\sum_{x\in Q}(2\sigma_xf(x)-f(x)^2)$ be the offset Rademacher complexity on $Q$. Suppose that setting any coordinates of a member of $\mathcal F$ to zero keeps it in $\mathcal F$, as holds for both classes below. Their proof then shows that for any set $Q$ of $2n$ distinct points, every proper estimator has worst-case expected excess risk at least
\[
R^o(Q,\mathcal F)-\tfrac12\max\{R^o(Q',\mathcal F):Q'\subseteq Q,\ \lvert Q'\rvert=n\}.
\]

In brief: put uniform mass on $Q$ with fixed hidden signs as labels; the learner gains nothing in expectation at unseen points and at most the offset complexity on the at most $n$ points it has seen. Zeroing coordinates ensures that enlarging the seen set to $n$ points does not decrease the unnormalized sum. We state the inequality on a fixed set of distinct points because the argument needs distinct points: the published construction attaches one sign to each entry of a tuple, which is ambiguous when an entry repeats. Fixing the set also avoids evaluating a supremum over all tuples.

\begin{proof}[Proof of Corollary~\ref{r13}]

Let $\varphi(g)=2g-g^2$.

For the $\ell_p$ ball take any $Q$. In the variable $\zeta=g^p\in[0,1]$, the function $\varphi(\zeta^{1/p})$ is increasing and concave for $p>2$, its second derivative being $\frac2p\zeta^{1/p-2}\bigl[\frac1p-1+(1-\frac2p)\zeta^{1/p}\bigr]<0$. By Jensen's inequality the maximum of $\sum_{i\le k}\varphi(g_i)$ subject to $\sum_ig_i^p\le1$ is $k\varphi(k^{-1/p})$, which increases with $k$. So $R^o(Q',\mathcal F)=\varphi(\lvert Q'\rvert^{-1/p})$. With $b=n^{-1/p}$ and $\xi=2^{-1/p}\in(2^{-1/2},1)$ the bound equals
\[
\varphi(\xi b)-\tfrac12\varphi(b)=(2\xi-1)b-(\xi^2-\tfrac12)b^2\ge b\bigl(\tfrac12-(1-\xi)^2\bigr)>0.4\,b.
\]

The same argument on a set $Q$ of $M\ge n$ points gives the comparator gain $\varphi(M^{-1/p})$. Given the sample, the signs at unseen points are still uniform, so the expected gain of $\hat f$ there is at most $0$, and at the at most $n$ seen points it is at most $\frac nM\varphi(n^{-1/p})$. Writing $M=xn$, the difference divided by $b$ tends to $2x^{-1/p}-2/x$, whose maximum over $x\ge1$ is $(2-2/p)p^{-1/(p-1)}$ at $x=p^{p/(p-1)}$.

For $\mathcal B_p$ take $Q=\{1,\dots,2n\}$. Then $R^o(Q',\mathcal B_p)=\lvert Q'\rvert^{-1}\sum_{i\in Q'}\varphi(i^{-1/p})$, the maximum in the subtracted term is attained at $\{1,\dots,n\}$, and the bound equals $\frac1{2n}\sum_{n<i\le2n}\varphi(i^{-1/p})\ge\frac12(2n)^{-1/p}$.

\end{proof}

Empirical risk minimization over either class attains $O(n^{-1/p})$ (RST, Lemma 11 and Table 1, integrating the tail). A minimizer exists because both classes are compact under pointwise convergence and the empirical risk depends on finitely many coordinates. So the bound is tight for proper estimators. Set beside Theorem~\ref{r7}, it shows that on these two convex classes, leaving the class improves the exponent of the rate. For nonconvex classes a gap in the exponent is classical: on a finite class selectors are held to $\sqrt{\log N/n}$ while improper aggregation achieves $\log N/n$ \citep{lee1998,juditsky2008}. \citet{vanerven2015} argue that when the risk minimizer over a class also minimizes over its convex hull, ``there is no inherent rate advantage in improper learning''. Their setting is one of $O(1/n)$ rates, far from the regime here. For convex reference sets, \citet{puchkin2023} summarize the known advantages of improper prediction as improvements ``in the dependence on some parameters''. In finite-dimensional linear regression, \citet{vaskevicius2020} improve on the dependence on norm bounds that \citet{shamir2014} showed unavoidable for proper estimators. Under log loss, \citet{foster2018} likewise improve the dependence on the norm in logistic regression by predicting improperly. Aggregation-of-leaders and the star estimator output convex combinations of members of the class and so remain proper on a convex class.

\citet{mendelson2017} describes his procedure as optimal ``for convex classes as a proper procedure''. His benchmark is different. The sample complexity he calls optimal (his Definition 1.5) includes an additive term proportional to $\lVert f^{\star}(X)-Y\rVert_{L_2}^2/\varepsilon$, and his analysis assumes a uniform integrability condition on differences of functions in the class. The comparison here is between distribution-free minimax rates.

\subsection{Online learning}\label{sec:online}

In online regression, at each round $t\le n$ the learner sees $x_t$, predicts $\hat y_t\in[-1,1]$ and then sees $y_t\in[-1,1]$. Regret is $\sum_t(\hat y_t-y_t)^2-\inf_{f\in\mathcal F}\sum_t(f(x_t)-y_t)^2$.

\begin{proof}[Proof of Proposition~\ref{r14}]

Present $z_1,\dots,z_n$ once each, with i.i.d. uniform signs $\sigma_t$ as labels. The learner's expected gain in each round is at most 0. The comparator with $f(z_t)=\kappa n^{-1/p}\sigma_t$ gains at least $\kappa n^{-1/p}$ per round.

\end{proof}

See Lemma 9 and Theorem 2 of \citet{rakhlin2014} and Lemma 8 and Corollary 13 of their longer version \citep{rakhlin2015}. For the classes of Theorem~\ref{r7} and Corollary~\ref{r11} the per-round online rate is $n^{-1/p}$. The matching upper bound is known for Hölder classes \citep{liautaud2024} and for Schatten balls \citep[Theorem 4]{raman2023}, which contain the $\ell_p$ ball as diagonal operators. For $\mathcal B_p$ the net in the supremum norm behind RST's (22) is also a sequential cover, so Theorem 1 of \citet{rakhlin2014} gives the same rate. This online rate is polynomially slower than the batch rate. The faster batch rate relies on repeated sampling from one distribution, which lets the learner trade a loss on unseen points for a larger gain on seen ones. An adversary who never repeats a point removes that trade. Between the two settings lies smoothed online learning, where \citet{block2022} note that their method recovers the dependence on the horizon in RST's rates for squared loss. \citet[Theorem 1]{dewasurendra2026smooth} determines the worst-case rate over classes whose fat-shattering dimension grows like $\varepsilon^{-p}$ when the reference distribution is hidden. For $p>2$ the regret in hindsight stays at $n^{1-1/p}$ up to logarithms even when the inputs are i.i.d. That rate is a worst case over classes, and the preprint notes that it need not be tight on each class. For $p>2$ its lower bound spreads the inputs over about $n$ points, so that at least half of the visits are first visits in expectation, much as in the proof of Proposition~\ref{r14}.

Gaps between online and batch rates for rough classes have been tabulated before. \citet[Table 3]{zadorozhnyi2021} set online $n^{-s/D}$ against i.i.d. $n^{-2s/(2s+D)}$ for Sobolev and Hölder balls, and \citet{liautaud2026} discuss the same gap for Besov balls. In both, the batch side is the risk against a target inside the class. Here both sides measure regret against a comparator.

\section{Schatten balls and dense inputs}\label{sec:schatten}

\subsection{What carries over}\label{sec:a1}

When the tree estimator is run on categorical inputs, the upper bound uses three facts about each group. The comparator's correlation is controlled by $\lVert c\rVert_2$ and $\lVert c\rVert_1$ as in Lemma~\ref{r17}. A correction with coefficient vector $h$ has squared $L_2(\mu)$ norm at most $\ell\lVert h\rVert_2^2$. The heavily weighted directions can be fitted separately at cost $O(R)$.

Consider $f(x)=\langle\theta,x\rangle$ with $\lVert\theta\rVert_{\ell_p}\le1$. If $\lVert x\rVert_2\le1$ in infinite dimension, such $f$ are unbounded. If $\lVert x\rVert_{p/(p-1)}\le1$ they are bounded, but rotating to the eigenbasis of $\mathbb Exx^\top$ destroys the $\ell_p$ geometry, and Lemma~\ref{r17}(a) is unavailable inside a spectral band. If $\lVert x\rVert_1\le1$ and coordinates are grouped by $\mathbb E\lvert x_i\rvert$, the correction step survives, because $(\sum_ih_ix_i)^2\le\sum_i\lvert x_i\rvert h_i^2$ and $\lVert c\rVert_1\le\mathbb E\lvert r\rvert$. What we lack is a base fit on the heavy coordinates whose leftover correlations obey the same two inequalities. These cases are open. The lower bounds of Appendices~\ref{sec:well} and \ref{sec:decoy} apply to each of them through the unit vectors. With Euclidean inputs the class lies outside the bounded setting of Section~\ref{sec:setting}, but the comparators used are bounded on the support of the hard distributions, so the lower bounds stand.

For operators between Hilbert spaces all three facts hold in the eigenbasis of the covariance, because Schatten norms are unitarily invariant. Operators into $\mathbb R$ have rank at most one. There a Schatten ball coincides with the Euclidean ball, so the matrix case says nothing about scalar $\ell_p$ balls.

\subsection{The result}\label{sec:a2}

\citet{raman2023} study this setting. Let $V$ and $W$ be separable infinite-dimensional real Hilbert spaces with orthonormal bases $(e_i)_{i\ge0}$ and $(\psi_i)_{i\ge0}$. Inputs satisfy $\lVert x\rVert\le1$, labels $\lVert y\rVert\le1$, and the loss is $\lVert\hat y-y\rVert^2$. Let $\mathcal S_p$ be the set of operators $f:V\to W$ with Schatten norm $\lVert f\rVert_p\le1$, and write $(w\otimes v)x=\langle v,x\rangle w$. The minimax regret $V_n(\mathcal S_p)$ is defined as in Section~\ref{sec:setting}, over estimators with values in the unit ball of $W$. \citet{raman2023} allow a general radius; all risks scale by its square.

Known bounds were $O(n^{-1/\max(p,2)})$ from above \citep{tabaghi2019} and $\Omega(\max\{n^{-1/(p-1)},\allowbreak n^{-2/p}\})$ from below (Raman, Subedi and Tewari, Theorem 8). In their Section~3 the same authors state that their online rates match the batch lower bounds. For $p>2$, where their online lower bound is $n^{1-1/p}$ (their Theorem 6), the next theorem shows that the batch rate is faster.

\begin{theorem}[Minimax regret for Schatten balls]\label{r25}

For $p>2$ and all $n\ge2$, $c\,n^{-\beta(p)}\le V_n(\mathcal S_p)\le C_p(1+\log n)^2\,n^{-\beta(p)}$. For $1\le p\le2$, $V_n(\mathcal S_p)$ is of order $n^{-1/2}$.

\end{theorem}

\runin{Lower bounds.} Apply the proof of Theorem~\ref{r2}, that is, Proposition~\ref{r15} and the decoy construction, with $\kappa=1/2$, inputs $z_i=e_i$, labels $\pm\psi_i$ in place of $\pm1$, the zero vector in place of the label 0, and comparator $\kappa M^{-1/p}\sum_i\sigma_i\psi_i\otimes e_i$. Components of a prediction at $e_i$ orthogonal to $\psi_i$ only add loss, so both proofs carry over verbatim. For $1\le p\le2$, run Proposition~\ref{r15} with exponent 2 and the shared output direction $\psi_1$; the comparator $a\sum_i\sigma_i\psi_1\otimes e_i$ has rank one and norm $1/2$. This is Theorem 3 of \citet{shamir2014}. Shamir states it for linear predictors, but on inputs that are basis vectors his proof applies to any estimator. The matching upper bound for $p\le2$ follows from Rademacher complexity (Raman, Subedi and Tewari, Section~4.1).

\subsection{The upper bound}\label{sec:a3}

Let $\Sigma=\mathbb Exx^\top$ and $C=\mathbb Eyx^\top$. For an operator $g$ the gain is $G(g)=2\langle g,C\rangle-\lVert g\Sigma^{1/2}\rVert_F^2$. Let $q=p/(p-1)$. We write $\lVert\cdot\rVert_{\mathrm{op}}$ for the operator norm and $\lVert\cdot\rVert_1$ for the nuclear norm.

\begin{lemma}[Norm inequalities]\label{r26}

(a) $\lVert\mathbb Euv^\top\rVert_F^2\le\lVert\mathbb Evv^\top\rVert_{\mathrm{op}}\,\mathbb E\lVert u\rVert^2$.\par (b) $\lVert\mathbb Euv^\top\rVert_1\le(\mathbb E\lVert u\rVert^2\,\mathbb E\lVert v\rVert^2)^{1/2}$.\par (c) $\lVert E\rVert_q\le\lVert E\rVert_1^{1-2/p}\lVert E\rVert_F^{2/p}$, and $\lVert E\rVert_q\le r_0^{1/2-1/p}\lVert E\rVert_F$ if $\mathrm{rank}\,E\le r_0$.

\end{lemma}

\begin{proof}

(a) With $E=\mathbb Euv^\top$, $\lVert E\rVert_F^2=\mathbb E\langle u,Ev\rangle\le(\mathbb E\lVert u\rVert^2)^{1/2}\lVert E\rVert_F\lVert\mathbb Evv^\top\rVert_{\mathrm{op}}^{1/2}$. (b) Take the supremum of $\mathbb E\langle u,Uv\rangle$ over $\lVert U\rVert_{\mathrm{op}}\le1$. (c) Apply Hölder's inequality to the singular values, using $1/q=(1-2/p)+\frac12\cdot\frac2p$.

\end{proof}

\begin{proof}[Proof of the upper bound in Theorem~\ref{r25}]

\runin{Estimator.} Split the sample into three parts of size $m=\lfloor n/3\rfloor$. Define $R$, $\lambda_{\mathrm{top}}$ and $\lambda_j=2^{-j}\lambda_{\mathrm{top}}$ as in Appendix~\ref{sec:s55}, and set $\lambda_0=200\log m/m$ and $K=\lceil2\log m\rceil$. If $m<100$, $\lambda_{\mathrm{top}}<4\lambda_0$ or $KR>0.1$, output zero. This happens only below a sample size depending on $p$, about $10^{11}$ at $p=3$ and $10^{16}$ at $p=4$.

\emph{Step 1.} Let $\hat\Sigma=\frac1m\sum_ix_ix_i^\top$ on part 1. Let $P_T$ project onto the span of its eigenvectors with eigenvalue at least $\lambda_{\mathrm{top}}$. Let $J$ be the first index with $\lambda_J\le2\lambda_0$, and for $1\le j\le J$ let $P_j$ project onto the span for eigenvalues in $[\max(\lambda_j,2\lambda_0),2\lambda_j)$. Let $P_0$ project onto the remainder and $P_r=I-P_T$. Set $\ell_j=3\lambda_j$ for all $j\ge0$ and $\bar J=J+1$. These spectral projections of the finite-rank operator $\hat\Sigma$ can be chosen measurably.

\emph{Step 2.} Let $z=\hat\Sigma_T^{-1/2}x$, where $\hat\Sigma_T=P_T\hat\Sigma P_T$ is inverted on the range of $P_T$. Cut part 2 into $K$ blocks of $m'=\lfloor m/K\rfloor$ samples and, starting from $\zeta_0=0$, iterate $\zeta_{l+1}=\zeta_l+\frac1{2m'}\sum_{i\in\text{block }l}(y_i-\zeta_lz_i)z_i^\top$. Set $\hat g=\zeta_K\hat\Sigma_T^{-1/2}$, or $\hat g=0$ if $P_T=0$. This approximates principal component regression after whitening.

\emph{Step 3.} On part 3 let $r_i=y_i-\hat gx_i$ and $h_j=\frac1m\sum_ir_i(P_jx_i)^\top$. Choose $u_j$ by Lemma~\ref{r18} with $\Lambda=\bar J\ell_j$ and $\nu=2/m$, using $(b,\alpha)=(2\lambda_j^{-(1/2-1/p)},1/2)$ for $j\ge1$ and $(3,1/p)$ for $j=0$. Put $t_j=u_j/(\bar J\ell_j)$ and output $x\mapsto\hat gx+\sum_jt_jh_jx$, projected onto the unit ball of $W$.

\runin{Covariance.} Let $Q=\Sigma+\lambda_0I$ and $\mathcal E=\{\frac34Q\preceq\hat\Sigma+\lambda_0I\preceq\frac54Q\}$. With $w=Q^{-1/2}x$ we have $\lVert w\rVert^2\le1/\lambda_0$ and $\mathbb Eww^\top\preceq I$. The centered summands $(w_iw_i^\top-\mathbb Eww^\top)/m$ have norm at most $U_0=1/(m\lambda_0)$; their summed second moment is at most $U_0$ in norm and $U_0/\lambda_0$ in trace. The Bernstein inequality of \citet{minsker2011} in the form (3.9), at deviation $1/4$, gives
\[
\Pr(\mathcal E^c)\le\frac{14}{\lambda_0}\exp\Bigl(-\frac{1/32}{U_0(1+1/12)}\Bigr)=\frac{14}{\lambda_0}m^{-600/104}\le m^{-2}.
\]

The prefactor in (3.9) divides the trace by any upper bound on the variance, here $U_0$. The final form (3.1) there uses the true effective rank, which can be much larger. The same substitution passes to Hilbert space through the approximation in Minsker's Section~3.2.

From now on condition on part 1 and assume $\mathcal E$. If a unit vector $v$ lies in a spectral subspace where $a_-\le\hat\Sigma\le a_+$ with $a_-\ge2\lambda_0$, then $\langle v,\Sigma v\rangle\in[0.8a_--0.2\lambda_0,\ \frac43a_++\frac13\lambda_0]\subseteq[0.7a_-,1.5a_+]$. Hence $P_j\Sigma P_j\preceq\ell_jP_j$ for $j\ge1$, $P_r\Sigma P_r\preceq1.5\lambda_{\mathrm{top}}P_r$, and $\langle v,\Sigma v\rangle\le3\lambda_0$ on the range of $P_0$.

\runin{Base.} On the range of $P_T$ the spectrum of $M_T=\mathbb Ezz^\top$ lies in $[0.7,1.5]$. Let $g^{\star}=CP_T(P_T\Sigma P_T)^+$ and $\zeta^{\star}=g^{\star}\hat\Sigma_T^{1/2}$, so that $0.7\lVert\zeta^{\star}\rVert_F^2\le\lVert\zeta^{\star}M_T^{1/2}\rVert_F^2\le1$. For $\epsilon_l=\zeta_l-\zeta^{\star}$ the conditional mean of $\epsilon_{l+1}$ is $\epsilon_l(I-M_T/2)$, and $\lVert I-M_T/2\rVert_{\mathrm{op}}^2\le0.43$ on that range. We have $\lVert z\rVert^2\le mR$ and $\mathbb E\lVert y-\zeta_lz\rVert^2\le1+1.5\lVert\epsilon_l\rVert_F^2$. Since $m\ge2K$ we get $m'\ge m/(2K)$, so $\Lambda_0=mR/m'\le2KR\le0.2$ and
\[
\mathbb E[\lVert\epsilon_{l+1}\rVert_F^2\mid\epsilon_l]\le(0.43+0.375\Lambda_0)\lVert\epsilon_l\rVert_F^2+\Lambda_0/4\le0.6\lVert\epsilon_l\rVert_F^2+\Lambda_0/4.
\]

Iterating, $\mathbb E\lVert\epsilon_K\rVert_F^2\le1.5\cdot0.6^K+\Lambda_0\le1.5/m+2KR$. With $e=g^{\star}-\hat g$ and $\mathrm{err}=\lVert e\Sigma^{1/2}\rVert_F^2\le1.5\lVert\epsilon_K\rVert_F^2$, this gives $\mathbb E[\mathrm{err}]\le3/m+3KR$. Off $\mathcal E$ or if $\mathrm{err}>1$ the excess risk is at most 4, and these events are charged as in Appendix~\ref{sec:s57}.

\runin{Decomposition.} Condition also on part 2 with $\mathrm{err}\le1$. Let $C^{\star}=C-g^{\star}\Sigma$, so that $C^{\star}P_T=0$, and $C'=C-\hat g\Sigma=C^{\star}+e\Sigma$. For any operator $h$, $G(g^{\star}+h)-G(g^{\star})=2\langle h,C^{\star}\rangle-\lVert h\Sigma^{1/2}\rVert_F^2\le2\langle hP_r,C^{\star}\rangle$, and $G(g^{\star})-G(\hat g)=\mathrm{err}$. Taking $h=f-g^{\star}$,
\[
G(f)-G(\hat g)\le\mathrm{err}+2\langle f,C'P_r\rangle-2\langle f,e\Sigma P_r\rangle.
\]

The operator $E=e\Sigma P_r$ has $\lVert E\rVert_1\le\lVert e\Sigma^{1/2}\rVert_F\lVert\Sigma^{1/2}\rVert_F\le\sqrt{\mathrm{err}}$ and $\lVert E\rVert_F^2\le1.5\lambda_{\mathrm{top}}\mathrm{err}$. By Lemma~\ref{r26}(c), $2\lvert\langle f,E\rangle\rvert\le2\sqrt{\mathrm{err}}\,(1.5\lambda_{\mathrm{top}})^{1/p}\le\mathrm{err}+1.5R$.

\runin{Groups.} Here $\mathbb E\lVert r\rVert^2\le2$. Let $C'_j=C'P_j$ and $A_j=\lVert C'_j\rVert_F^2$. Then $\mathbb Eh_j=C'_j$ and
\[
\mathbb E\lVert h_j\Sigma^{1/2}\rVert_F^2\le\lVert C'_j\Sigma^{1/2}\rVert_F^2+\tfrac1m\mathbb E\bigl[\lVert r\rVert^2\langle P_jx,\Sigma P_jx\rangle\bigr]\le\ell_j(A_j+2/m).
\]

Charging $\lVert\sum_jt_jh_j\Sigma^{1/2}\rVert_F^2\le\bar J\sum_jt_j^2\lVert h_j\Sigma^{1/2}\rVert_F^2$ for cross terms, the expected gain of the corrections before projection is at least $\sum_j((2u_j-u_j^2)A_j-u_j^2\nu)/(\bar J\ell_j)$. For $j\ge1$ the rank of $C'_j$ is at most $1/\lambda_j$ because $\mathrm{tr}\,\hat\Sigma\le1$, so $2\langle f,C'_j\rangle\le2\lambda_j^{-(1/2-1/p)}A_j^{1/2}$. For $j=0$, $\lVert C'_0\rVert_1\le\sqrt2$ and $2\langle f,C'_0\rangle\le3A_0^{1/p}$. As in Appendix~\ref{sec:s57} these bounds are uniform in $f$.

Lemma~\ref{r18} and the summation of Appendix~\ref{sec:s57}, with $\bar J=O(\log m)$ in place of $d$ and a single family of groups, bound the sum of the deficits by $C_p(1+\log m)^2R$. The first tail term carries $(\log m)^{2/(p-1)}$, which exceeds $(\log m)^2$ for $p<3$; the strict inequality $1/(p-1)>\beta(p)$ absorbs it. Adding $2\,\mathrm{err}+1.5R$ and the bad events proves Theorem~\ref{r25}.

\end{proof}
\end{document}